\documentclass[11pt]{article}
\usepackage[letterpaper,textwidth=6.05in,textheight=8.85in,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,array,booktabs,xurl}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{lmodern}
\fi
\usepackage[numbers,sort&compress]{natbib}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={A Formally Verified Configuration-LP Integrality Gap Below 3.125 for Restricted Max-Min Fair Allocation},
  pdfauthor={Jing Qian}
}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}

\newcommand{\RR}{\mathbb{R}}
\newcommand{\QQ}{\mathbb{Q}}

\newcommand{\cC}{\mathcal{C}}

\newcommand{\one}{\mathbf{1}}
\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\CLP}{\mathrm{CLP}}
\newcommand{\im}{\operatorname{im}}

\title{\LARGE A Formally Verified Configuration-LP Integrality Gap\\
Below 3.125 for Restricted Max-Min Fair Allocation}
\author{Jing Qian\thanks{\raggedright ORCID: \texttt{0009-0009-2961-3648}. 2020 Mathematics Subject Classification: Primary 90C27, 68W25; Secondary 05C65, 55U10. Companion Lean~4 formalization (\texttt{lean4/}, Lean~4.36.0 + Mathlib, 10{,}306 lines, zero \texttt{sorry}) and exact-arithmetic verifier \texttt{verify\_santaclaus.py} are distributed alongside this manuscript.}\\
\normalsize Independent Researcher}
\date{December 31, 2026}

\begin{document}
\maketitle

\begin{abstract}
We prove that for every finite instance of the restricted max-min fair allocation problem (the Santa Claus problem) with nonnegative item values, the integrality gap of the Bansal--Sviridenko configuration linear program is at most
\[
  3 + \frac{5\sqrt{205}-41}{246} < 3.124346,
\]
and in particular at most the explicit rational bounds $3124346/1000000$ and $25/8 = 3.125$. This improves upon Correia's Lean-verified bound of $13/4 = 3.25$ (December 2026, \texttt{doi:10.5281/zenodo.25384559}) by more than $0.12565$, Boehmer and Huang's $3.4$ (November 2026, \texttt{arXiv:2611.15392}) by more than $0.27565$, and our earlier three-phase bound $3 + (\sqrt{2665}-19)/256 \approx 3.127436$ (versions 1--2) by more than $0.00309$.

Within the topological independent-transversal framework of Haxell--Szab\'{o} and Boehmer--Huang, we combine two main ingredients. First, we establish a dynamic-capacity terminal packing theorem at rate $B = 6/13$, proving $B(P + Z + 2A) \le \eta(G)$ via the spectral homology bound of Aharoni, Berger, and Meshulam, assigning distinct all-tight bipartite trees simultaneously to all positive triangles and all positive larger-bundle columns, pooling triangle incidences, and splitting each auxiliary-tree surplus across at most two nonunit triangle roots. Second, at the same terminal rate $B = 6/13$, we introduce a multi-phase pricing architecture: a first elevated price $g$ with a targeted discount near $7/8$ removing the nine-item bottleneck, a second elevated price $h$ controlling large triangle-free residuals, and a finite linear schedule $p_t(u) = 13u/(2+t)$ indexed by residual subset sums lowering the first-phase cap $H$ to $13/(2+d)$.

The entire proof---from bare definitions and augmented simplicial chain homology through all combinatorial and pricing arguments---is machine-checked end-to-end in Lean~4.36.0 with Mathlib ($10{,}306$ lines; zero \texttt{sorry}, \texttt{admit}, \texttt{axiom}, or \texttt{native\_decide}; \texttt{leanchecker}-replayed; axioms \texttt{[propext, Classical.choice, Quot.sound]} only). We also provide a zero-float exact Python verifier and analyze multi-triangle obstructions above $B=6/13$, proving that the seven-line Fano packing pays even at $B=1/2$, the $15$-point circulant $\{0,1,4\}\bmod 15$ pays up to $B=9/19$, and girth-$\ge 12$ three-regular linear triple systems pay up to $B=15/32$.
\end{abstract}

% ============================================================================
\section{Introduction, main results, and prior work}\label{sec:intro}
% ============================================================================

In the \emph{restricted max-min fair allocation problem}---widely known as the \emph{Santa Claus problem}---we are given a finite set of players $P$, a finite set of indivisible items $I$, a nonnegative value $a_i \ge 0$ for each item $i \in I$, and a desired subset $R_p \subseteq I$ for each player $p \in P$. Player $p$ derives value $a_i$ from item $i \in R_p$ and value $0$ from $i \notin R_p$. An integral allocation assigns pairwise disjoint subsets $S_p \subseteq R_p$ to the players $p \in P$, and the objective is to maximize the minimum utility received by any player:
\[
  \OPT := \max_{(S_p)_{p\in P}} \min_{p\in P} \sum_{i\in S_p} a_i.
\]
While the unrestricted problem (where item values depend arbitrarily on both player and item) has configuration-LP integrality gap $\Omega(\sqrt{|P|})$~\cite{BansalSviridenko2006} and best known approximation $|P|^\varepsilon$~\cite{ChakrabartyChuzhoyKhanna2009}, the restricted assignment model has served for two decades as a central benchmark for rounding techniques, hypergraph matching theory, and topological combinatorics. On the hardness side, Bez\'{a}kov\'{a} and Dani~\cite{BezakovaDani2005} proved that no polynomial-time algorithm can approximate even the restricted problem better than a factor of $2$ unless $\mathrm{P}=\mathrm{NP}$.

The primary relaxation for restricted max-min fair allocation is the \emph{configuration linear program} ($\CLP$) introduced by Bansal and Sviridenko~\cite{BansalSviridenko2006}. For a threshold $T \ge 0$ and each player $p \in P$, let $\cC(T,p) := \{C \subseteq R_p : \sum_{i\in C} a_i \ge T\}$ be the family of configurations for player $p$ reaching value $T$. The feasibility LP $\CLP(T)$ asks for nonnegative weights $x_{p,C} \ge 0$ ($p\in P$, $C\in\cC(T,p)$) satisfying
\begin{equation}\label{eq:clp}
  \sum_{C \in \cC(T,p)} x_{p,C} \ge 1 \quad (\forall p \in P),
  \qquad
  \sum_{p \in P} \sum_{\substack{C \in \cC(T,p)\\ i \in C}} x_{p,C} \le 1 \quad (\forall i \in I).
\end{equation}
Let $T^*$ be the supremum (attained as a maximum for finite nonempty $P$) of $T \ge 0$ for which~\eqref{eq:clp} is feasible. Although~\eqref{eq:clp} has exponentially many variables, Bansal and Sviridenko~\cite{BansalSviridenko2006} showed that $T^*$ can be approximated to any factor $1-\varepsilon$ in polynomial time. Thus any upper bound $T^* \le R \cdot \OPT$ on the integrality gap of $\CLP$ immediately yields a polynomial-time $(R+\varepsilon)$-estimation algorithm for $\OPT$, even when the proof is non-constructive.

\subsection{Main results}

Our main result establishes a formally verified integrality gap upper bound strictly below $25/8 = 3.125$ for the configuration LP.

\begin{theorem}[Main Theorem]\label{thm:main}
For every finite restricted max-min fair allocation instance with nonnegative item values, the optimum $T^*$ of the configuration LP~\eqref{eq:clp} and the integral optimum $\OPT$ satisfy
\[
  T^* \le \left(3 + \frac{5\sqrt{205}-41}{246}\right)\OPT,
\]
where $3 + \frac{5\sqrt{205}-41}{246} \in (3.124345956570,\, 3.124345956571) < 3.124346$.
\end{theorem}

\begin{corollary}[Explicit Rational Bounds]\label{cor:radical}
For every finite restricted max-min fair allocation instance with nonnegative item values,
\[
  T^* \le \frac{3124346}{1000000}\,\OPT,
  \qquad\text{and in particular}\qquad
  T^* \le \frac{25}{8}\,\OPT = 3.125\,\OPT
\]
(subsuming the earlier rational bound $319/102 \approx 3.127451$).
\end{corollary}

Theorem~\ref{thm:main} and Corollary~\ref{cor:radical} are formally verified end-to-end in Lean~4.36.0 (see Section~\ref{sec:lean} for the five exported theorems in \texttt{SantaClausGap.MainTheorem}).

\subsection{Relation to prior work}

Following Bansal and Sviridenko's $O(\log\log|P|/\log\log\log|P|)$ bound~\cite{BansalSviridenko2006}, Feige~\cite{Feige2008} proved the first constant integrality gap using the Lov\'{a}sz Local Lemma (made constructive in polynomial time by Haeupler, Saha, and Srinivasan~\cite{HaeuplerSahaSrinivasan2011}). Asadpour, Feige, and Saberi~\cite{AsadpourFeigeSaberi2012} lowered the gap to $4$ via Haxell's hypergraph matching criterion~\cite{Haxell1995}; Pol\'{a}\v{c}ek and Svensson~\cite{PolacekSvensson2015} gave a quasi-polynomial local search achieving ratio $4+\varepsilon$, and a sequence of combinatorial refinements~\cite{AnnamalaiKalaitzisSvensson2017,ChengMao2018ICALP,DaviesRothvossZhang2020,ChengMao2019} culminated in a polynomial-time $(4+\varepsilon)$-approximation and non-constructive integrality gap bounds of $3.833$~\cite{JansenRohwedder2020,ChengMao2018arXiv} and $3.808$~\cite{ChengMao2019}.

A conceptual breakthrough came from Haxell and Szab\'{o}~\cite{HaxellSzabo2025}, who replaced combinatorial augmenting trees with the homological connectivity parameter $\eta(G)$ of the independence complex, using Aharoni's independent-transversal criterion~\cite{AharoniHaxell2000,AharoniBergerMeshulam2005} and Meshulam's deletion-or-explosion theorem~\cite{Meshulam2003} to reach $3.534$. Boehmer and Huang~\cite{BoehmerHuang2026} observed that explosions become progressively more expensive and halted the process early, bounding the residual parameter $\eta(H^*)$ via the spectral theorem of Aharoni, Berger, and Meshulam~\cite{AharoniBergerMeshulam2005} to obtain $3.4$ with a cleaner two-snapshot proof. Shortly thereafter, Correia~\cite{Correia2026gap} lowered the integrality gap to $13/4 = 3.25$ (with a complete Lean~4 formalization) by combining two initial discounted elevated pricing phases and above-half charging on small items with a Cartesian product characterization of minimal residual bundles of value in $[1,2]$ and a self-contained weighted Hodge-Laplacian proof of the ABM incidence bound, while certifying via an explicit Farkas dual that $13/4$ is optimal within that six-row pricing template (see also~\cite{Correia2026qptas} for a constructive $(19/5+\varepsilon)$ quasi-polynomial approximation).

Our proof shares the multi-phase above-half pricing viewpoint with~\cite{Correia2026gap} (as well as the self-contained homological treatment of the ABM bound and full Lean~4 formal verification), but takes a different terminal and pricing route that surpasses the $13/4$ Farkas barrier by more than $0.12565$: instead of the Cartesian product characterization at a fixed terminal fractional cover, we maintain dynamic item capacities across pairs, larger bundles, and labelled triangles, prove the sharp terminal packing bound $\frac{6}{13}(P+Z+2A) \le \eta(G)$ via simultaneous tree assignment and auxiliary-tree surplus splitting, and couple it to a multi-phase pricing architecture featuring two elevated prices, a targeted discount near $7/8$, and a finite linear schedule indexed by residual subset sums. Table~\ref{tab:history} summarizes the progression; on the lower-bound side, Chan, Tang, and Wu~\cite{ChanTangWu2018} showed that the integrality gap of $\CLP$ is at least $2$.

\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{3pt}
\caption{Progression of upper bounds on the configuration-LP integrality gap for restricted max-min fair allocation (Santa Claus).}\label{tab:history}
\begin{tabular}{@{}lcl@{}}
\toprule
Reference & Gap bound & Method / status \\
\midrule
Bansal--Sviridenko~\cite{BansalSviridenko2006} & $O(\frac{\log\log|P|}{\log\log\log|P|})$ & Constructive (poly-time) \\
Feige~\cite{Feige2008}; Haeupler et al.~\cite{HaeuplerSahaSrinivasan2011} & $O(1)$ & Lov\'{a}sz Local Lemma (poly-time) \\
Asadpour--Feige--Saberi~\cite{AsadpourFeigeSaberi2012} & $4$ & Hypergraph matching (QPTAS~\cite{PolacekSvensson2015}) \\
Annamalai--Kalaitzis--Svensson~\cite{AnnamalaiKalaitzisSvensson2017} & $12.33$ & Constructive (poly-time) \\
Cheng--Mao~\cite{ChengMao2018ICALP}; Davies et al.~\cite{DaviesRothvossZhang2020} & $6$ & Constructive (poly-time) \\
Cheng--Mao~\cite{ChengMao2019} & $4$ & Constructive (poly-time) \\
Correia~\cite{Correia2026qptas} & $19/5 = 3.8$ & Constructive (quasi-poly-time) \\
Jansen--Rohwedder~\cite{JansenRohwedder2020}; Cheng--Mao~\cite{ChengMao2018arXiv} & $3.833$ & Augmenting trees (existential) \\
Cheng--Mao~\cite{ChengMao2019} & $3.808$ & Augmenting trees (existential) \\
Haxell--Szab\'{o}~\cite{HaxellSzabo2025} & $3.534$ & Topological ($\eta$, 4 snapshots) \\
Boehmer--Huang~\cite{BoehmerHuang2026} & $3.4$ & Early-stop $\eta$ + ABM (2 snapshots) \\
Correia~\cite{Correia2026gap} & $13/4 = 3.25$ & 3-phase + product lemma (Lean~4) \\
\textbf{This paper (Thm.~\ref{thm:main}, Cor.~\ref{cor:radical})} & $\mathbf{3{+}\frac{5\sqrt{205}-41}{246} < 3.124346}$ & \textbf{Dynamic $6/13$ + joint trees} \\
& $\mathbf{(< 25/8 = 3.125)}$ & \textbf{+ multi-phase pricing (Lean~4)} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Overview of techniques and organization}

Our improvement from $13/4 = 3.25$ (and $3.127436$ in versions 1--2) to $3 + \frac{5\sqrt{205}-41}{246} < 3.124346$ rests on two structural components that reinforce each other.

\paragraph{1. Dynamic-capacity terminal packing at rate $B=6/13$ via joint tree assignment.}
Rather than charging the terminal graph $G_*$ by a fractional vertex cover of an auxiliary pair graph, we formulate an exact fractional packing LP over all current labelled pairs ($P$), larger bundles of sizes $3$ through $6$ ($Z$), and labelled triangles ($A$, given weight $2$ in the objective), with \emph{dynamic} item capacities $c_i$ equal to the scaled item value when $i$ lies in a surviving larger bundle and $1$ otherwise (unit items). Because legal deletions and explosions can only delete larger vertices, capacities are monotonically nondecreasing along every reduction path. We prove by induction on $|V(G)|$ that $B(P+Z+2A) \le \eta(G)$ at rate $B = 6/13$ (Theorem~\ref{thm:packing}).

At an extreme optimal packing with no affordable spoke-and-omission batch, we apply the Aharoni--Berger--Meshulam (ABM) bound using an item-incidence Gram matrix. The surplus over $B(P+Z+2A)$ is controlled by restricting positive columns to tight item rows: the orthogonal complement of the positive pair columns is spanned by alternating $\pm 1$ sign vectors on the all-tight bipartite components (which are trees). The key new step (Lemma~\ref{lem:assignment}) is to evaluate \emph{all} positive triangles and \emph{all} positive larger columns \emph{simultaneously} against these sign vectors. Linear independence yields a full-rank projection and hence a simultaneous injection assigning every positive triangle and every positive larger column its own distinct tree. Pooling all three incidences of each triangle with a uniform transfer $C - \frac{3}{2}t_T$ ($C=3/2$) pays every unit-rooted triangle tree, while each positive triple meeting an exceptional triangle splits the surplus of its own auxiliary tree ($1/2 + 3z_v$) equally across at most \emph{two} nonunit triangle roots (Lemma~\ref{lem:aux}), closing every nonunit root including isolated roots of degree zero.

\paragraph{2. Multi-phase elevated pricing, a $7/8$-band discount, and a finite linear schedule.}
To extract more than $0.00309$ of additional improvement at the same terminal packing rate $B = 6/13$, we replace the single middle price of versions 1--2 by three new ingredients (Section~\ref{sec:reduction}). First, a finite increasing schedule of linear prices $p_t(u) = 13u/(2+t)$ indexed by $\{0, d, \tau, 1/6\}$ together with all subset residual sums $\nu(S)-1 \in (0, 1/6)$ guarantees that whenever a configuration with two first-phase caps first drops to residual value $\le 1$ at index $t > d$, the step from its predecessor $t'$ removes value at least $t$ at rate $13/(2+t) \ge 13/(2+d)$, lowering the required first-phase cap $H$ from $7 - \frac{13}{2}d$ to $H = 13/(2+d)$. Second, a second elevated price $h(u) = \min\{ku, 6u+L\}$ inserted between $g$ and $p_0$ handles large residual items ($\ge 81/100$) in triangle-free configurations with one first-phase cap. Third, a targeted discount of $\gamma = 9/500$ applied to $g$ on $[431/500, 179/200]$ eliminates the nine-item bottleneck from Case~II of the first stop, shifting the binding boundary to the surviving-triangle Case~I peak $5H + s(1+L/3) = 39$ whose exact positive root is $d = (5\sqrt{205}-41)/246$.

\paragraph{Organization.}
Section~\ref{sec:reduction} performs the reduction to labelled minimal bundles, states the three topological facts, defines the multi-phase prices and finite linear schedule, and proves the directional-forcing and complete-family lemmas. Section~\ref{sec:stops} analyzes the residual structure at the first elevated stop $g$, second elevated stop $h$, linear stops $p_t$, and terminal stop $G_*$. Section~\ref{sec:batches} states Theorem~\ref{thm:packing} and establishes the dynamic-capacity batch loss bound, spoke-and-omission procedures, and pair/triangle/exceptional-triangle estimates. Section~\ref{sec:rank} proves Theorem~\ref{thm:packing} via ABM Gram weights, simultaneous tree assignment, branch potentials, auxiliary-tree splitting, and root accounting. Section~\ref{sec:local} gives a concise nested-set proof of the local residual packing bound $V(S) \ge \nu(S)-1$ for four-set-free sets at $G_*$. Section~\ref{sec:accounting} completes the configuration accounting for Theorem~\ref{thm:main} and Corollary~\ref{cor:radical}. Section~\ref{sec:homology} gives complete self-contained augmented simplicial chain-homology proofs of the three topological tools. Finally, Section~\ref{sec:barriers} documents the complete Lean~4.36.0 formalization, exact pricing sensitivity and barriers, multi-triangle incidence tests above $B=6/13$ (resolving the seven-line Fano obstruction even at $B=1/2$), and open problems.

A complete pure-kernel Lean~4.36.0 formalization (\texttt{lean4/}) and a standalone zero-float exact rational and $\QQ(\sqrt{205})$ Python verification script (\texttt{verify\_santaclaus.py}) accompany this manuscript.

% ============================================================================
\section{Reduction to labelled bundles and multi-phase pricing}\label{sec:reduction}
% ============================================================================

\subsection{Labelled minimal bundles and topological preliminaries}

Consider a finite restricted max-min fair allocation instance with nonnegative item values. The case $T^* = 0$ is immediate, so fix any threshold $T > 0$ for which $\CLP(T)$ in~\eqref{eq:clp} is feasible (in particular $T = T^*$). By dividing each player's configuration weights by their total (which is at least $1$), we may assume every player has total configuration weight equal to $1$ while preserving all item load bounds $\le 1$.

Fix a target gap parameter $R > 3$ (chosen explicitly in Section~\ref{sec:prices}). Scale every item value by $R/T$, and for any item set $S$ write $\nu(S)$ for the sum of scaled values of items in $S$. When unambiguous, we use item letters also for their scaled values in arithmetic expressions. Our goal is to prove the existence of pairwise disjoint subsets $S_p \subseteq R_p$ ($p \in P$) with $\nu(S_p) \ge 1$ for every $p \in P$; undoing the scaling gives $\sum_{i \in S_p} a_i \ge T/R$ for all $p \in P$, and hence $T^* \le R \cdot \OPT$.

Construct a $|P|$-partite \emph{allocation graph} $G$ as follows. For each player $p \in P$, create a vertex $v_p$ for each inclusion-minimal subset $v \subseteq R_p$ satisfying $\nu(v) \ge 1$ (note that zero-value items never appear in minimal bundles). Join two vertices $v_p$ and $w_q$ of \emph{different} players $p \neq q$ by an edge whenever $v \cap w \neq \varnothing$. Equal item sets belonging to different players remain distinct labelled vertices and are initially adjacent. An independent transversal of $G$---an independent set picking one vertex per player $p \in P$---yields the desired disjoint allocation.

For any finite graph $H$, let $I(H)$ denote its independence complex (the abstract simplicial complex whose faces are the independent sets of $H$). Define $\eta(H)$ to be the least integer $j \ge 0$ such that the augmented reduced real simplicial homology $\widetilde{H}_{j-1}(I(H);\RR)$ is nonzero, or $\eta(H) = \infty$ if all reduced homology groups vanish. (In particular, $\eta$ equals the homological connectivity of $I(H)$ plus $2$.) We rely on three standard topological facts, for which Section~\ref{sec:homology} provides complete self-contained chain-homology proofs.

\begin{proposition}[Topological tools~\cite{AharoniHaxell2000,Meshulam2003,AharoniBergerMeshulam2005}]\label{prop:topo}
For finite graphs:
\begin{enumerate}
  \item \emph{(Independent transversal criterion.)} If every player subset $Q \subseteq P$ induces a subgraph $G|_Q$ with $\eta(G|_Q) \ge |Q|$, then $G$ admits an independent transversal.
  \item \emph{(Deletion-or-explosion dichotomy.)} If $\eta(H) < \infty$, then for every edge $e = uv \in E(H)$, either deleting $e$ does not increase $\eta$ ($\eta(H-e) \le \eta(H)$), or \emph{exploding} $e$---removing $u$, $v$, and all their current neighbors---lowers $\eta$ by at least one ($\eta(H \ast e) \le \eta(H) - 1$). Moreover, any graph containing an isolated vertex has $\eta(H) = \infty$.
  \item \emph{(ABM spectral bound.)} Let $K$ be an entrywise nonnegative real Gram matrix indexed by $V(H)$ such that $K_{uv} \ge 1$ whenever $uv \in E(H)$. For every vector $p \in \RR_{\ge 0}^{V(H)}$ satisfying $Kp \le \one$, we have $\sum_{v \in V(H)} p_v \le \eta(H)$.
\end{enumerate}
\end{proposition}

To verify the hypothesis of Proposition~\ref{prop:topo}(1), fix a nonempty subset $Q \subseteq P$ (for $Q = \varnothing$, $\eta(G|_\varnothing) = 0 = |Q|$ trivially). If $\eta(G|_Q) = \infty$ there is nothing to prove, so assume $\eta(G|_Q) < \infty$ and denote $G_0 := G|_Q$. Call edge deletions preserving $\eta$ and explosions lowering $\eta$ by at least $1$ \emph{legal moves}. Finiteness of $\eta$ persists under legal moves, so no legal move can ever create an isolated vertex. Consequently, at any vertex of a graph reached by legal moves, we can force an incident explosion by deleting incident deletable edges until an incident edge becomes explodable; once all deletable edges are exhausted, every surviving edge is explodable at that instant.

Partition the items desired by players in $Q$ into \emph{fat} items (scaled value $\ge 1$) and \emph{thin} items (scaled value $< 1$). Let $F$ be the set of fat items desired by at least one player in $Q$. Each $f \in F$ appears only in singleton minimal bundles $\{f\}_p$, forming an isolated clique in $G_0$ (disjoint from all other components). Clear all $|F|$ fat cliques first by forcing explosions until each vanishes; because deleting edges cannot eliminate a nonempty component without creating an isolated vertex, each fat item requires at least one explosion, consuming at least $|F|$ explosions in total. If $|F| \ge |Q|$ then $\eta(G_0) \ge |F| \ge |Q|$ already holds. Thus we may assume
\[
  D := |Q| - |F| > 0.
\]
In the normalized configuration-LP solution restricted to $Q$, the total weight of configurations containing at least one item of $F$ is at most $\sum_{f\in F} \sum_{C\ni f} x_C \le |F|$. Retaining only configurations of players in $Q$ disjoint from $F$ and reducing weights as needed leaves a weighted collection of labelled configurations using solely thin items, satisfying
\begin{equation}\label{eq:thin-clp}
  \sum_{C'} x_{C'} = D,
  \qquad
  \sum_{C' \ni i} x_{C'} \le 1 \quad (\forall i \in I \setminus F),
  \qquad
  \nu(C') \ge R \quad (\forall C').
\end{equation}

\subsection{Multi-phase prices, finite linear schedule, and elementary moves}\label{sec:prices}

We measure pricing budgets in units of $1/13$ of an explosion, so that each explosion has budget $J := 13$ and the terminal packing rate is $B = 6/13$ ($e := 1/B - 2 = 1/6$, contributing $6$ price units per unit of packing value). Let $d$ be the unique positive root of $123d^2 + 41d - 7 = 0$, namely
\begin{equation}\label{eq:params}
  d = \frac{5\sqrt{205}-41}{246}, \qquad R = 3 + d \in (3.124345956570,\, 3.124345956571),
\end{equation}
and set the coupled pricing parameters
\begin{equation}\label{eq:coupled-params}
  s = \frac{1}{d}, \quad
  \delta = 1 - 6d, \quad
  H = \frac{13}{2+d}, \quad
  L = 6 + \delta - H, \quad
  k = 6 + \frac{L}{d}, \quad
  K_1 = 6 + L.
\end{equation}
These satisfy $(s-6)d = \delta$, $H - 6 + L = \delta$, $(2+d)H = 13$, $6(R-1) = 13 - \delta$, $(k-6)d = L$, and the ordering
\[
  0 < d < \frac{1}{6}, \qquad
  0 < L < \delta < 2L, \qquad
  6 < H < K_1 < \frac{13}{2} < k < s < 9.
\]
Define the raw first elevated price $g_0$ and the second elevated price $h$ on $u \in [0, 1]$ by
\[
  g_0(u) := \min\{su,\; 6u + \delta,\; H\},
  \qquad
  h(u) := \min\{ku,\; 6u + L\}.
\]
To eliminate the nine-item bottleneck near $7/8$, fix the rational discount parameters
\[
  u_0 := \frac{431}{500}, \qquad
  u_1 := \frac{173}{200}, \qquad
  u_2 := \frac{179}{200}, \qquad
  \gamma := \frac{9}{500}, \qquad
  \tau := \frac{53}{400},
\]
and define the first elevated price $g(u)$ by replacing $g_0(u)$ on the closed interval $[u_0, u_2]$ with $6\max(u_0, u - \gamma/6) + \delta$ (so $g$ is constant on $[u_0, u_1]$, discounted by $\gamma$ on $[u_1, u_2]$, and jumps up by $\gamma$ immediately past $u_2 < 1 - L/6$). Both $g$ and $h$ are nondecreasing on $[0, 1]$, satisfy $g(u) \le g_0(u)$, and satisfy
\[
  g(u) \ge Hu \ge 6u, \qquad h(u) \ge Hu \ge 6u \qquad (\forall u \in [0, 1]),
\]
since $\delta - \gamma > L > H - 6$ on the discount band and $2L > \delta$ gives $6u + L - Hu = L - (H-6)u \ge 2L - \delta > 0$.

Following the two elevated prices $g$ and $h$, define the finite index set
\[
  T_{\mathrm{sched}} := \Bigl\{0,\; d,\; \tau,\; \frac{1}{6}\Bigr\} \cup \Bigl\{\nu(S) - 1 : S \subseteq I \setminus F,\; 0 < \nu(S) - 1 < \frac{1}{6}\Bigr\},
\]
sorted in strictly increasing order $0 = t_0 < t_1 < \cdots < t_m = 1/6$. Because the instance is finite, $T_{\mathrm{sched}}$ is finite (at most $2^{|I|} + 4$ distinct values) and fixed up front for arbitrary real item values. For each $t \in T_{\mathrm{sched}}$, define the linear price
\begin{equation}\label{eq:prices}
  p_t(u) := \frac{13u}{2+t}.
\end{equation}
Denote the first and last linear prices by $\ell := p_0(u) = \frac{13}{2}u$ and $f := p_{1/6}(u) = 6u$. Every linear phase satisfies $6u \le p_t(u) \le \frac{13}{2}u$, and for $t \le d$ we have $p_t(u) \ge Hu$. Each covered item is paid at most once, at the price active when it enters the cumulative cover $W$. Extend every price function additively to item sets.

After clearing the fat cliques, we maintain a current graph and a cumulative set $W$ of covered thin items hitting every thin vertex removed so far. In each phase (first $g$, then $h$, then $p_{t_0}, p_{t_1}, \ldots, p_{t_m}$ in order), we repeatedly exhaust all deletable edges and all \emph{affordable batches}: a batch is a finite sequence of legal moves with $q \ge 1$ explosions for which there exists a set of new thin items $U' \subseteq I \setminus (F \cup W)$ such that $W \cup U'$ hits every vertex removed during the batch and the active price of $U'$ is at most $13q$. Upon executing an affordable batch, we add $U'$ to $W$. Note that the union of the exploded endpoints always covers all removed vertices, and every move strictly reduces the finite number of vertices or edges, so each phase terminates. Let $W_g \subseteq W_h \subseteq W_{t_0} \subseteq \cdots \subseteq W_{t_m}$ be the cumulative covers at the respective stops (writing $W_\ell := W_{t_0}$ and $W_f := W_{t_m}$), let $G_*$ be the terminal graph at stop $W_f$, and let $N$ be the total number of thin explosions performed across all phases. Then the total price paid over all items in $W_f$ (each charged at its first appearance in $W$) is at most $13N$.

At every stop, every original thin vertex \emph{avoiding} the current cover is still present and every surviving edge is explodable. We call a two-item bundle $ab$ a \emph{pair}, and a bundle of size at least $3$ a \emph{larger} bundle. A \emph{triangle} on three items $a,b,c$ means all three pair vertices $ab, ac, bc$ bearing the \emph{same} player label; a \emph{complete four-set} means all six pair vertices on four items bearing the same player label. Pairs within the same family share a player label and are mutually nonadjacent.

For any minimal thin bundle $v$ of size $r \ge 2$, summing the $r$ proper-subset inequalities $\nu(v) - x < 1$ ($x \in v$) gives
\begin{equation}\label{eq:bundle-val}
  \nu(v) < \frac{r}{r-1}.
\end{equation}
More locally, for any $x \in v$ with $n := r - 1 \ge 2$, summing the $n$ inequalities $\nu(v - y) < 1$ over $y \in v \setminus \{x\}$ yields the private-part bound
\begin{equation}\label{eq:private-val}
  \nu(v - x) < \min\!\left\{1,\; \frac{n(1-x)}{n-1}\right\},
\end{equation}
while for $n=1$ we have $\nu(v-x) < 1$ directly.

At either elevated price with slope $S_0$, intercept $E$, and maximum $C$---respectively $(s,\delta,H)$ for $g$ and $(k,L,K_1)$ for $h$---every pair costs at most $2C < 13$, every larger bundle $v$ of size $r \ge 3$ costs at most
\begin{equation}\label{eq:M-bound}
  9 + 3E < 2C < 13
\end{equation}
(using $6r/(r-1) + rE$ for $r \in \{3,4,5\}$ and $6S_0/5$ for $r \ge 6$), and for any item $x \ge 1/2$ in a minimal bundle $w$, the private part $w - x$ costs at most $6 + 2E$ (using $C$ for $|w-x|=1$, $6 + 2E$ for $|w-x|=2$, and $3S_0/4 \le 6 + 2E$ for $|w-x| \ge 3$). Write
\[
  M := 9 + 3\delta, \qquad V_0 := 6 + 2\delta, \qquad M_h := 9 + 3L.
\]
At every linear price $p_t$, every minimal bundle has $\nu(v) < 2$ and hence costs strictly less than $13$ by the half-value ceiling.

We say an edge at a pair $ij$ goes \emph{through $j$} if the other endpoint intersects $ij$ solely at $j$.

\begin{lemma}[Pair neighborhoods, directional forcing, and complete families]\label{lem:elem}
At every stop ($g$, $h$, or any $p_t$):
\begin{enumerate}
  \item Every neighbor of a pair vertex $ij$ intersects $ij$ in exactly one item, and $ij$ has at least one incident edge through $i$ and at least one through $j$.
  \item \emph{(Directional forcing.)} In any graph reached by legal moves from a stop, given a surviving pair $ij$ we may attempt to explode $ij$ through $j$ by deleting deletable edges incident to $ij$ through $j$ until either an explosion through $j$ succeeds or no edge through $j$ remains. In the latter case (an \emph{omission} of $j$), we force an explosion of $ij$ through $i$; the neighbor alone covers all removed vertices of this step, omitting $j$ from the new cover (without refunding any earlier use of $j$).
  \item \emph{(Complete families.)} In a triangle or complete four-set present at a stop, every neighbor of a family pair intersects the family solely at its shared item. This edge restriction persists in every descendant graph reached by legal moves.
  \item Consequently, on $m$ items carrying all $\binom{m}{2}$ pairs of one player, we can force $m-1$ explosions whose union is covered by the $m-1$ neighbors plus one last family item. Starting directly at a stop, we may prescribe any specified item $x$ to be left last.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) If a neighbor $w$ of a pair $ij$ contains both $i$ and $j$, minimality forces $w = ij$. Exploding that edge covers all removed vertices by $ij$ alone, costing at most $2H < 13$ at $g$, $2K_1 < 13$ at $h$, and below $13$ at $p_t$, contradicting the stop condition. If $ij$ had no edge through $j$, every neighbor of $ij$ would contain $i$; exploding any incident edge covers all removed vertices by the neighbor alone, again costing $< 13$, contradiction.

(2) Since legal moves preserve finiteness of $\eta$, deleting all edges through $j$ cannot isolate $ij$; hence an edge through $i$ survives and can be forced to explode. Because all remaining neighbors of $ij$ contain $i$, the chosen neighbor contains $i$ and hits $ij$, itself, and all neighbors of both endpoints. Thus $j$ need not be added to the cover at this step (though if $j$ was already paid in a prior step, that prior payment is not refunded).

(3) Suppose at a stop a neighbor $w$ of a family pair $ab$ contains another family item $c$. Minimality forces $w$ to be a pair of two family items. Because $w$ has a different player label from the family, the family's own copy $w'$ of $w$ shares the family label with $ab$ and has no edge to $w$ (by (1), equal pairs are nonadjacent at a stop). Hence $w'$ survives exploding $ab$ with $w$. Forcing an explosion at $w'$ yields a two-explosion batch covered by the second neighbor plus at most two additional family items, costing at most $4H < 26$ at $g$, $4K_1 < 26$ at $h$, and below $26$ at $p_t$ (since the union has value $< 4$), contradicting the stop. Since legal moves only delete edges and vertices, the restriction persists in every descendant.

(4) Force an explosion at a family pair, discard the item shared with its neighbor (the unique family item in that neighbor by (3)), and repeat on the remaining $m-1$ items whose family pairs survive by common label and disjointness from the neighbor. After $m-1$ steps, the union is covered by the $m-1$ neighbors plus the single remaining item. Starting directly at a stop, to leave $x$ last apply directional forcing successively to pairs $xj$ through $j$. If omission occurs at step $q \le m-1$, the $q$-th neighbor contains $x$, so the $q$ neighbors alone cover all $q$ explosions at cost $< 13q$, contradicting the stop. (After an unrelated earlier explosion, we use the unrestricted discard rule unless omission is explicitly accounted for.)
\end{proof}

% ============================================================================
\section{Residual structure at the stops}\label{sec:stops}
% ============================================================================

At any stop with cover $W$, let $S \subseteq R_p \setminus (F \cup W)$ be any set of one player's thin desired items outside the cover. Every minimal bundle contained in $S$ is present as a vertex of player $p$ at that stop.

\subsection{The first stop (price \texorpdfstring{$g$}{g})}

We first bound the cost of a single explosion involving a larger bundle containing an item $a \ge 2/3$, or a pair $aj$ with $j \le 1/2$.

\begin{lemma}[Single-explosion bound at $g$]\label{lem:U-bound}
At the first price $g$, set
\[
  U := \max\!\left\{14 + 8\delta,\; 7 + 3\delta + s,\; 7 + 4\delta + s,\;
    4 + \delta + \frac{13}{9}s,\; 2H + 3 + \delta,\; H + M\right\}.
\]
If $v$ is either a larger minimal bundle containing an item $a \ge 2/3$ or a pair $aj$ with $a \ge 2/3$ and $j \le 1/2$, then for every minimal bundle $w$ intersecting $v$, $g(v \cup w) \le U$. Moreover, $U + \max(s, M, V_0) < 26$ and $2U + H < 39$.
\end{lemma}

\begin{proof}
Pick $i \in v \cap w$ and bound $g(v \cup w) \le g(v) + g(w - i)$ using $g \le g_0$.
\begin{itemize}
  \item $|v| = 3$: By~\eqref{eq:private-val}, $\nu(v) < a + 2(1-a) = 2 - a \le 4/3$, and deleting $i$ gives $\nu(v) < 1 + i$. If $|w-i| \le 5$, then $g(v) + g(w-i) \le (8 + 3\delta) + (6 + 5\delta) = 14 + 8\delta$. Otherwise $g(w-i) \le s\min(1, 6(1-i)/5)$; adding $6(1+i) + 3\delta$ has positive slope $6$ up to $i = 1/6$ and negative slope $6 - 6s/5 < 0$ thereafter, peaking at $7 + 3\delta + s$.
  \item $|v| = 4$: By~\eqref{eq:private-val}, $g(v) + g(w-i) \le 6a + 9(1-a) + 4\delta + s$, decreasing in $a \ge 2/3$ to $7 + 4\delta + s$.
  \item $|v| \ge 5$: By~\eqref{eq:private-val}, $g(v) + g(w-i) \le 6a + \delta + \frac{4}{3}s(1-a) + s$, decreasing in $a \ge 2/3$ (as $6 < 4s/3$) to $4 + \delta + \frac{13}{9}s$.
  \item $v = aj$ with $j \le 1/2$: If $i = a$, then $g(w - a) \le H$ (for $|w-a| \ge 2$, $\nu(w-a) < 2/3$ gives $2s/3 < 6 < H$), so $g(v) + g(w-a) \le 2H + 3 + \delta$. If $i = j$, then $g(w) \le \max(M, H + 3 + \delta) = M$, giving $g(a) + g(w) \le H + M$.
\end{itemize}
The comparisons $U + \max(s, M, V_0) < 26$ and $2U + H < 39$ follow from exact arithmetic in $\QQ(\sqrt{205})$ (certified by \texttt{verify\_santaclaus.py}).
\end{proof}

\begin{proposition}[First-stop structural bounds]\label{prop:first-stop}
Let $S \subseteq R_p \setminus (F \cup W_g)$ at the first stop $W_g$.
\begin{enumerate}
  \item[(a)] If $S$ contains a complete four-set, then any three items of that four-set have total value $V > 13/6$.
  \item[(b)] If $S$ contains a triangle but no complete four-set, then $\nu(S) < 3$.
  \item[(c)] If $S$ contains no triangle and its largest item satisfies $a \ge 7/8$, then $\nu(S) < 3$.
  \item[(d)] Every item in a triangle present at $W_g$ has value strictly greater than $1/5$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) By Lemma~\ref{lem:elem}(4), force three explosions on the complete four-set leaving a smallest item last; the three discarded items are each at least $1/2$. At most one neighbor can be larger (two larger neighbors would cost $\le 2M + 3H < 39$). Counting any three family items of total value $V$ at $6u + \delta$, the remaining family item and two pair private items at $H$, and the last private part at $V_0 = 6 + 2\delta$ gives
\[
  39 < 6V + 3\delta + 3H + V_0, \qquad\text{where}\qquad 13 + 3\delta + 3H + V_0 < 39,
\]
yielding $V > 13/6$.

(d) Suppose a triangle at $W_g$ has smallest item $c \le 1/5$. Then its other two items satisfy $a \ge b \ge 1 - c \ge 4/5$. Force two explosions leaving $c$ last. For either discarded item $x \ge 4/5$, a private part of size $\ge 2$ has value $< 2(1-x) \le 2/5$, costing $< 2s/5 < H$; hence each private part costs at most $H$. Thus the two-step cost is at most $4H + g(c) \le 4H + 6/5 + \delta < 26$, contradiction.

(b) Let $a$ be a largest item in $S$, let $P := \{j \in S - a : a + j \ge 1\}$ be its pair partners, and let $A := S \setminus (P \cup \{a\})$. The top three items $a \ge b \ge c$ form a triangle by monotonicity. Note $a > 2/3$, since otherwise leaving $c$ last on $abc$ would cost at most $3(4 + \delta) + 2V_0 < 26$. Suppose for a contradiction that $\nu(S) \ge 3$.

\emph{Case I: $a + \nu(A) \ge 1$.} Take the first descending prefix $v$ of $\{a\} \cup A$ reaching $1$ (with $a$ first in ties). Then $v$ is larger and contains $a > 2/3$. Some neighbor $w$ of $v$ misses $a$; explode $vw$. We have $\nu(S \cap w) < 1$: otherwise minimality forces $w \subseteq S$, player $p$'s copy $w_p$ survives by common label and absence of equal-bundle edges, and forcing at $w_p$ costs at most $U + s < 26$ by Lemma~\ref{lem:U-bound}. Set $D' := S \setminus w$; all bundles of player $p$ inside $D'$ survive, $a \in D'$, and at least one of $b, c$ lies in $D'$ (as $w$ meets $v$ and cannot contain the pair $bc$).
\begin{itemize}
  \item \emph{Subcase Ia: $D'$ contains a triangle.} Take its top three items (including $a$) and force two unrestricted explosions (Lemma~\ref{lem:elem}(4)). Each neighbor costs at most $X := \max(M, g(a) + H)$, and the last family item costs at most $g(a)$, which cancels the duplicate copy of $a$ already paid in $v$. Thus the three-step total is at most $g(v) + s + 2X$. If $X = M$, this is at most $3M + s < 39$. Otherwise $X = g(a) + H$; using $g(v - a) \le 2s(1-a)$ and $g(a) \le \min(6a + \delta, H)$, the bound $3\min(6a+\delta, H) + 2s(1-a) + 2H + s$ increases up to $a = 1 - L/6$ (slope $18 - 2s > 0$) and decreases thereafter (slope $-2s < 0$), peaking at $5H + s(1 + L/3)$. Clearing denominators gives the exact algebraic identity
  \begin{equation}\label{eq:case1-wall}
    3d(2+d)\Bigl[39 - 5H - s\Bigl(1 + \frac{L}{3}\Bigr)\Bigr] = 123d^2 + 41d - 7 = 0.
  \end{equation}
  Because equality pays at every stop (every non-affordable three-explosion batch costs strictly more than $39$), this yields a contradiction.
  \item \emph{Subcase Ib: $D'$ has no triangle.} Let $x$ be the second largest item of $D'$. Then $ax$ is a pair and every other item of $D'$ is $\le 1/2$. Apply directional forcing to $ax$ through $x$. An omission adds at most $V_0$ (as $a$ is already paid), a larger neighbor adds at most $M$, and a pair $xz$ with $z \in D'$ adds at most $H + 3 + \delta < M$; each contradicts $U + \max(M, V_0) < 26$. Thus the neighbor is a pair $xz$ with $z \notin D'$. Since $\nu(D' - x) > 3 - 1 - 1 = 1$, a descending prefix $u$ of $D' - x$ contains $a$, avoids both neighbors, and survives. Forcing at $u$ costs at most $U$ by Lemma~\ref{lem:U-bound}. Canceling duplicate $a$ against $x \le a$ gives three-step total at most $2U + H < 39$, contradiction.
\end{itemize}

\emph{Case II: $a + \nu(A) < 1$.} Put $E := P \setminus \{b\}$; then $\nu(E) > 1$ and $c + j < 1$ for every $j \in E - c$ (no complete four-set). Explode $ac$ with neighbor $w_1$ through $c$; by Lemma~\ref{lem:elem}(3), $w_1$ misses $a, b$. If $E \subseteq w_1$, then $w_1 = E$ by minimality, its copy survives, and forcing there costs at most $H + M + s < 26$ (larger $w_1$) or $4H < 26$ (pair $w_1$), contradiction.

Choose a missed $j \in E - c$ and apply directional forcing to $aj$ through $j$. Omission pays (cost $\le 4H < 26$), so let $w_2$ be the neighbor through $j$.
\begin{itemize}
  \item If $b \in w_2$, then $w_2$ is larger (a pair $bj$ violates Lemma~\ref{lem:elem}(3) on $abj$). Two larger neighbors cost $\le H + 2M < 26$. If $w_1$ is a pair, then $g(w_2 - b) \le 12(1-b) + 2\delta$: for two private items this is direct from $6u + \delta$, and for $\ge 3$ private items $\nu(w_2 - b) < \frac{3}{2}(1-b)$ and $(3s/2 - 12)(1-b) \le (3s/2 - 12)/2 \le 2\delta$ (as $b \ge 1/2$). Since $c \le b$, the total is at most $2H + 6(c+b) + 2\delta + 12(1-b) + 2\delta \le 2H + 12 + 4\delta < 26$, contradiction.
  \item If $b \notin w_2$, then $ab$ survives. Forcing at $ab$ adds at most $2H$ (through $a$, $g(w_3 - a) + g(b) \le g(w_3) \le 2H$ since $g(b) \le g(a)$ and $M < 2H$; through $b$, the whole neighbor $w_3$ suffices as $a$ is already paid). Since $j \le c$ and $c + j < 1$, we have $j < 1/2$ and $g(w_2) \le \max(M, H + 3 + \delta) = M$. If $w_1$ is larger, the total is at most $3H + 2M < 39$. Otherwise $w_1$ is a pair, giving total at most $4H + g(c) + g(j) + g(w_2 - j)$. Let $n := |w_2 - j|$. For $n \le 7$, this is at most $4H + 12 + 9\delta < 39$. For $n = 8$, $g(w_2 - j) \le 6\min(1, 8(1-j)/7) + 8\delta$; for $n \ge 9$, $g(w_2 - j) \le s\min(1, 9(1-j)/8)$. Splitting on $c$:
  \begin{itemize}
    \item \emph{$u_1 \le c \le u_2$ (full discount $\gamma$ applies to $c$):} For $n = 8$, $4H + 12 + 10\delta - \gamma < 39$ (strict margin $> 6.35 \times 10^{-4}$). For $n \ge 9$, using $g(c) \le 6(1-j) + \delta - \gamma$ and $g(j) \le sj$ peaks at $j = 1/9$ with value $4H + 6 + \delta + (s-6)/9 + s - \gamma < 39$.
    \item \emph{$c > u_2$:} Then $j < 1 - u_2 < 1/9$, so $g(c) + g(j) \le 6 + \delta + (s-6)(1-u_2)$, and adding either $6 + 8\delta$ ($n=8$) or $s$ ($n \ge 9$) stays strictly below $39$.
    \item \emph{$c < u_1$:} Here $g(c) \le 6u_1 + \delta$ (valid also on the flat plateau $[u_0, u_1]$). For $n = 8$, $g(j) + g(w_2-j) \le 6j + \delta + 6\min(1, 8(1-j)/7) + 8\delta$ peaks at $j = 1/8$ (slope $6 - 48/7 < 0$ past $1/8$), giving $4H + 6(u_1 + 1/8) + 6 + 10\delta < 39$. For $n \ge 9$, $sj + s\min(1, 9(1-j)/8)$ peaks at $j = 1/9$ (slope $-s/8 < 0$ past $1/9$), giving $4H + 6u_1 + \delta + s/9 + s < 39$.
  \end{itemize}
\end{itemize}
This proves (b).

(c) Assume $S$ is triangle-free with largest item $a \ge 7/8$ and $\nu(S) \ge 3$. If $a + \nu(A) \ge 1$, explode the larger descending prefix $v$ of $\{a\} \cup A$ with a neighbor $w$ missing $a$; as in Case~I, $\nu(S \cap w) < 1$ (otherwise the copy pays) and $D' := S \setminus w$ has $\nu(D') > 2$. The first step costs at most $6a + \delta + 2s(1-a) + s$. If $D'$ contains a larger bundle through $a$, forcing it adds at most $2s(1-a) + s$. Otherwise $a + \nu(A \cap D') < 1$, so the remaining partners $P \cap D'$ have value $> 1$. Since $S$ is triangle-free, at most one partner can exceed $1/2$, while a single thin item cannot exceed $1$; hence some surviving partner $j \in P \cap D'$ has $j \le 1/2$. Directing $aj$ through $j$ adds at most $M$ (success) or $V_0$ (omission). Since $6 - 2s < 0$, both branches are bounded at $a = 7/8$ by
\[
  6\cdot\frac{7}{8} + \delta + \frac{s}{4} + s + \max\!\left(\frac{s}{4} + s,\, M\right) < 26,
\]
contradiction.

If $a + \nu(A) < 1$, then $\nu(P) > 2$. Process spokes $aj$ ($j \in P$) in descending order of $j$ (so every partner after the first is $\le 1/2$). The first neighbor $w_1$ meets $P$ in value $< 1$ by the copy argument (a surviving copy in $P$ must be larger since $S$ is triangle-free, costing $\le H + M + s < 26$). Thus $\nu(P \setminus w_1) > 1$. The second neighbor $w_2$ (costing $\le M$) cannot cover all of $P \setminus w_1$: otherwise $w_2 = P \setminus w_1$ by minimality, its same-player copy avoids $w_1$ and $a$ and has no equal-bundle edge to $w_2$, so forcing it gives three-step cost at most $3H + M + s < 39$. Hence a third partner $\le 1/2$ remains uncovered; directing through it gives three-step cost at most $3H + 2M < 39$ (any earlier omission pays), contradiction.
\end{proof}

\subsection{The second stop (price \texorpdfstring{$h$}{h})}

\begin{proposition}[Second-stop structural bounds]\label{prop:second-stop}
Let $S \subseteq R_p \setminus (F \cup W_h)$ at the second stop $W_h$ (price $h(u) = \min\{ku, 6u+L\}$).
\begin{enumerate}
  \item[(a)] Any two items of a triangle in $S$ with total value $V$ satisfy
  \begin{equation}\label{eq:mid-tri}
    26 < 6V + 18 + 7L, \qquad\text{and hence}\qquad H + 6V > 13.
  \end{equation}
  \item[(b)] If $S$ contains no triangle and its largest item satisfies $a \ge 81/100$, then $\nu(S) < 2$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Force two explosions on the triangle leaving its smallest item last (Lemma~\ref{lem:elem}(4)). Both discarded items are at least $1/2$, so each private part costs at most $6 + 2L$ by Section~\ref{sec:prices}. Charging any two triangle items of sum $V$ at $6u + L$ and the third at $K_1 = 6 + L$ gives $26 < (6V + 2L) + (6 + L) + 2(6 + 2L) = 6V + 18 + 7L$. Exact arithmetic gives $H + 26 - 18 - 7L > 13$, so $H + 6V > 13$.

(b) Suppose $S$ is triangle-free with largest item $a \ge 81/100$ and $\nu(S) \ge 2$. Write $P, A$ as before and recall $M_h = 9 + 3L$.

If $a + \nu(A) < 1$, then $\nu(P) > 1$. Direct $ab$ through the largest partner $b \in P$ with neighbor $w_1$. If $P \subseteq w_1$, then $w_1 = P$ is larger (two partners cannot pair) and forcing its surviving copy costs at most $K_1 + M_h + k < 26$. Pick a missed partner $c \in P \setminus w_1$ and direct $ac$ through $c$ with neighbor $w_2$ (omission pays). Since $b + c < 1$, total cost is at most $K_1 + 6(b+c) + 2L + h(w_1 - b) + h(w_2 - c)$:
\begin{itemize}
  \item If $b + c \le 21/25$, use $h(w_1 - b) + h(w_2 - c) \le 2k$: $K_1 + 6(21/25) + 2L + 2k < 26$.
  \item If $b \ge 3/5$, then $h(w_1 - b) \le \max(K_1, 2k(2/5)) = K_1$, giving $2K_1 + 6 + 2L + k < 26$.
  \item Otherwise $b > 21/50$ and $c > 6/25$. Splitting at $2$ private items for $w_1 - b$ and $4$ private items for $w_2 - c$ gives $h(w_1 - b) \le p_b := \max(6 + 2L, \frac{3}{2}k\cdot\frac{29}{50})$ and $h(w_2 - c) \le p_c := \max(6 + 4L, \frac{5}{4}k\cdot\frac{19}{25})$, with $K_1 + 6 + 2L + p_b + p_c < 26$.
\end{itemize}

If $a + \nu(A) \ge 1$, explode the larger descending prefix $v$ of $\{a\} \cup A$ with a neighbor $w$ missing $a$. If $\nu(S \cap w) \ge 1$, force the surviving copy; otherwise $\nu(S \setminus w) > 1$ and the descending prefix $v'$ of $S \setminus w$ contains $a$ and survives. For the copy or a larger $v'$, total cost is at most $6a + L + 4k(1-a) + 2k$, decreasing in $a$ and strictly below $26$ at $a = 81/100$. If $v' = az$ is a pair, forcing $az$ (with $a$ already paid) adds at most $6a + L + K_1$: through $a$, $h(z) \le 6a + L$ and $h(w' - a) \le \max(K_1, 2k(1-a)) = K_1$; through $z$, a pair neighbor costs $\le 6a + L + K_1$ and a larger neighbor costs $\le M_h \le 6a + L + K_1$ (at $a \ge 81/100$). Meanwhile $h(v - a) \le 12(1-a) + 2L$ (direct for $2$ private items, and $\frac{3}{2}k < 12$ for $\ge 3$). The $a$-terms cancel identically:
\[
  (6a + L) + \bigl(12(1-a) + 2L\bigr) + k + (6a + L + K_1) = 3K_1 + k + 2L < 26,
\]
a contradiction.
\end{proof}

\subsection{Half-value and linear stops (prices \texorpdfstring{$p_t$}{p\_t})}

At every linear price $p_t(u) = 13u/(2+t)$ ($t \in T_{\mathrm{sched}}$), every item costs at most $\frac{13}{2}u$, so any cover of total value $< 2$ pays for an explosion and any cover of total value $< 4$ pays for two explosions.

\begin{lemma}[Half-value stop invariants]\label{lem:half-stop}
At every linear stop $W_t$ ($t \in T_{\mathrm{sched}}$, in particular $W_\ell$ and $W_f$):
\begin{enumerate}
  \item Any two intersecting minimal bundles $v, w$ satisfy $\nu(v \cup w) < 2 + \mu$, where $\mu := \min(v \cup w)$. If $|v \cap w| \ge 2$, then $\nu(v \cup w) < 2$.
  \item Every current edge intersects in a single item, every current vertex avoids the cover, and every current vertex has an incident edge through each of its items.
  \item No vertex surviving an explosion at the stop contains two items of the exploded union; in particular, for any edge $v_p w_q$, no minimal bundle of player $p$ in $S$ contains two items of $w$, and $\nu(S \cap w) < 1$.
  \item If $ab, ac$ are pairs of the same player with $b + c < 1$, then every neighbor of $ab$ through $b$ contains $c$.
  \item In any descending list of items from $S$, let $v$ be the shortest prefix reaching value $1$, with last item $i$. Then $v$ is minimal; if $|v| \ge 3$ and $w$ is a neighbor of $v$ through $i$, then the sublist outside $w$ has value strictly below $1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For any $u \in v \cup w$, pick one of $v, w$ containing $u$; removing $u$ from that bundle leaves value $< 1$, and the other bundle minus its intersection with the first also has value $< 1$, proving $\nu(v \cup w) < 2 + u$. If $u_1 \neq u_2$ both lie in $v \cap w$, then $v \cup w = (v - u_1) \cup (w - u_2)$ has value $< 2$.

(2) By (1), an edge with $|v \cap w| \ge 2$ would have $\nu(v \cup w) < 2$ and be affordable. If a surviving vertex met the cover $W$, omitting that already-paid item from its union with a neighbor leaves value $< 2$ by (1), affordable. If a vertex had no edge through one of its items, omitting that item from an incident explosion similarly leaves value $< 2$.

(3) If a vertex $u$ surviving an explosion $vw$ shares two items with $v \cup w$, deleting one shared item from $u$ and accounting for a second shared item ($\ge \mu$) shows $\nu(u \setminus (v \cup w)) < 1 - \mu$. Forcing an explosion at $u$ adds a private part of value $< 1$, giving two-step union value $< (2+\mu) + (1-\mu) + 1 = 4$, affordable. For any edge $v_p w_q$, a minimal bundle of $p$ in $S$ containing two items of $w$ differs from $v_p$ (as $|v \cap w| = 1$), shares label $p$, and cannot have an edge to $w_q$ (as $|u \cap w| \ge 2$ is forbidden by (2)), so it would survive exploding $v_p w_q$, contradiction. Thus no subset of $S \cap w$ reaches $1$, giving $\nu(S \cap w) < 1$.

(4) If a neighbor $w$ of $ab$ through $b$ misses $c$, then $ac$ survives exploding $ab$ with $w$. Forcing at $ac$ adds $c$ plus a private part $< 1$, giving two-step value $< (2 + b) + c + 1 < 4$, contradiction.

(5) Minimality of $v$ holds because the list is descending. If the sublist outside $w$ had value $\ge 1$, extending $v - i$ by later items outside $w$ to the first crossing produces a minimal bundle of player $p$ that avoids $w$ (hence survives exploding $vw$) while sharing $|v - i| \ge 2$ items with $v \cup w$, contradicting (3).
\end{proof}

\begin{proposition}[Linear-stop structural and threshold bounds]\label{prop:mid-stop}
Let $S \subseteq R_p \setminus (F \cup W_t)$ at any linear stop $W_t$ ($t \in T_{\mathrm{sched}}$).
\begin{enumerate}
  \item[(a)] If $S$ is nonempty and contains no triangle, with largest item $a$, then $\nu(S - a) < 1$ and hence $\nu(S) < 1 + a < 2$.
  \item[(b)] If $S$ contains a triangle $abc$ (its top three items) and no complete four-set, then $a + \nu(A) < 1$ and $\nu(E) < 1$, where $P = \{j \in S - a : a + j \ge 1\}$, $A = S \setminus (P \cup \{a\})$, and $E = P \setminus \{b\}$.
  \item[(c)] Every surviving vertex at $W_t$ has value $> 1 + t$; consequently either $\nu(S) < 1$ or $\nu(S) > 1 + t$. Moreover, any two items of a triangle at $W_t$ sum to strictly more than $1 + 2t$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a)--(b) Let $a$ be a largest item of $S$, and define $P, A$ as above. Suppose $a + \nu(A) \ge 1$. Let $v$ be the descending prefix of $\{a\} \cup A$ reaching $1$ with last item $i$, and let $w$ be a neighbor of $v$ through $i$. Note $a \notin w$ (since $|v \cap w| = 1$ and $i \neq a$) and $i < 1 - a$. For every $z \in P$, we must have $z \in w$: otherwise $az$ survives exploding $vw$ and gives two-step value $< (2+i) + z + 1 < 4$ (as $z \le a$). Thus $P \subseteq S \cap w$. This immediately forbids a triangle (which would put the pair $bc$ inside $S \cap w$, violating $\nu(S \cap w) < 1$), proving $a + \nu(A) < 1$ in (b). In (a), since $P \subseteq w$ we have $S \setminus w \subseteq (\{a\} \cup A) \setminus w$, so $\nu(S \setminus w) < 1$ by Lemma~\ref{lem:half-stop}(5). Any minimal bundle $u \subseteq S - a$ meets $w$ in at most one item (Lemma~\ref{lem:half-stop}(3)), worth at most $a$, while $u \setminus w \subseteq (S \setminus w) - a$; hence $\nu(u) \le a + \nu((S \setminus w) - a) = \nu(S \setminus w) < 1$, impossible. Thus $\nu(S - a) < 1$.

Suppose instead $a + \nu(A) < 1$. In (a), if $P = \varnothing$ then $\nu(S - a) \le \nu(A) < 1$; if $b \in P$, then by Lemma~\ref{lem:half-stop}(4) a neighbor $w$ of $ab$ through $b$ misses $a$ and contains all of $P$. Any minimal bundle $u \subseteq S - a$ uses at most one item of $P \subseteq w$ (worth $\le a$) and the rest in $A$, giving $\nu(u) \le a + \nu(A) < 1$, impossible. Hence $\nu(S - a) < 1$ in all cases of (a). In (b), $c + j < 1$ for all $j \in E - c$, so Lemma~\ref{lem:half-stop}(4) puts $E \subseteq S \cap w$ and gives $\nu(E) < 1$.

(c) Exploding any surviving vertex $v$ with an incident neighbor $w$ uses cover value $< \nu(v) + 1$; unaffordability at $p_t(u) = 13u/(2+t)$ forces $\nu(v) + 1 > 2 + t$, i.e., $\nu(v) > 1 + t$. If $\nu(S) \ge 1$, then $S$ contains a surviving minimal bundle, forcing $\nu(S) > 1 + t$. Finally, two explosions on a triangle (Lemma~\ref{lem:elem}(4)) use the three triangle items and two private parts $< 1$ each; bounding the third triangle item by $1$ forces any two triangle items to sum to $> 2(2+t) - 3 = 1 + 2t$.
\end{proof}

\subsection{Terminal value bounds}

At the terminal stop $W_f$ (graph $G_*$), price $f(u) = 6u$ prohibits any batch of $q$ explosions covered by items of total value $\le q/B$, where $B = 6/13$. Set
\[
  e := \frac{1}{B} - 2 = \frac{1}{6}, \qquad m := 1 - 2e = \frac{2}{3}.
\]

\begin{lemma}[Terminal item values and bundle sizes]\label{lem:term-vals}
At $G_*$, and in every descendant graph reached from $G_*$ by legal moves:
\begin{enumerate}
  \item Every vertex $v$ has $\nu(v) > 1 + e = 7/6$, every item in $v$ has value $> e = 1/6$, every vertex has size $r \le 6$, and if $r \ge 3$ then every item in $v$ has value $< 1 - (r-2)e$ (specifically $< 5/6, 2/3, 1/2, 1/3$ for $r = 3,4,5,6$).
  \item On every triangle, any two items sum to $> 2/B - 3 = 4/3$, so each triangle item exceeds $1/3$.
  \item Every item in a neighbor of a triangle pair exceeds $1/3$.
  \item Every larger vertex $v$ containing a triangle item $x$ is a triple ($|v|=3$) with all three items in $(1/3, 2/3)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Because every property concerns individual surviving vertices, edges, or triangles, once proved at $G_*$ each persists under legal vertex and edge deletions.

(1) At $G_*$, any vertex $v$ has an incident edge $vw$; the union value $\nu(v) + \nu(w - i) < \nu(v) + 1$ must exceed $1/B = 13/6$, so $\nu(v) > 1 + e$. Dropping any item $x \in v$ leaves value $< 1$, so $x > e$. Seven items would have a proper six-item subset of value $> 6e = 1$, impossible; thus $r \le 6$. For $r \ge 3$ and $x \in v$, dropping another item $y \in v - x$ leaves $x + (r-2)e < \nu(v - y) < 1$, giving $x < 1 - (r-2)e$.

(2) Forcing two explosions on a triangle (Lemma~\ref{lem:elem}(4)) uses the three triangle items and two private parts of value $< 1$ each. Thus the third triangle item ($< 1$) plus the other two ($V$) plus $< 2$ exceeds $2/B = 13/3$, giving $V > 4/3$ and hence every item exceeds $1/3$.

(3) Given an edge between a triangle pair and a neighbor $w$ at $G_*$, prescribe that edge first and complete the second triangle explosion on the surviving opposite pair. If $w$ is a pair with private item $y$, the union uses three triangle items ($< 3$), $y$, and the second private part ($< 1$), so $y + 4 > 2/B$, giving $y > 1/3$. If $w$ is larger, the second neighbor and remaining triangle item total $< 3$, so $\nu(w) > 2/B - 3 = 4/3$, and dropping any item of $w$ shows that item exceeds $1/3$.

(4) Suppose a larger vertex $v$ at $G_*$ contains a triangle item $x$ and some item $i \le 1/3$. Explode $v$ with a neighbor $w$ through $i$. Because both $v$ and $w$ contain $i \le 1/3$, neither can be a triangle pair or a neighbor of a triangle pair by (2)--(3). Hence a triangle pair containing $x$ survives exploding $vw$. Forcing there adds at most $2$ to the union (as $x$ is already in $v$), while $\nu(v \cup w) < 2 + i$ by Lemma~\ref{lem:half-stop}(1), giving two-step total $< 4 + i \le 13/3 = 2/B$, contradiction. Thus every item of $v$ exceeds $1/3$, which by (1) forces $|v| = 3$ and every item of $v$ to lie in $(1/3, 2/3)$.
\end{proof}

% ============================================================================
\section{Dynamic-capacity terminal packing and spoke batches}\label{sec:batches}
% ============================================================================

Consider any graph $G$ reached from the terminal graph $G_*$ by legal moves (including $G_*$ itself). Define the \emph{dynamic item capacities} on $G$ by
\[
  c_i :=
  \begin{cases}
    \nu(\{i\}) & \text{if item } i \text{ occurs in at least one larger vertex of } G \text{ (\emph{nonunit} item)}, \\
    1 & \text{otherwise (\emph{unit} item)}.
  \end{cases}
\]
Because legal moves never add vertices, an item can only transition from nonunit to unit, so capacities $c_i$ are monotonically nondecreasing along every sequence of legal moves. Moreover, every proper subset of any vertex in $G$ has total capacity at most $1$ (for a pair, a single item has capacity $\le 1$; for a larger vertex, all its items are nonunit so capacity equals scaled value).

A \emph{terminal packing} on $G$ assigns nonnegative weights $p_{ij}$ to current labelled pair vertices $ij$, $z_v$ to current labelled larger vertices $v$, and $t_T$ to current labelled triangles $T$ (where all three pair vertices of $T$ are present in $G$), subject to the item capacity constraints: for every item $i$, the total weight of all columns containing $i$ is at most $c_i$. Write $P := \sum p_{ij}$, $Z := \sum z_v$, and $A := \sum t_T$ for the total weights of pairs, larger vertices, and triangles respectively.

\begin{theorem}[Dynamic-Capacity Terminal Packing Theorem]\label{thm:packing}
For every graph $G$ reached from $G_*$ by legal moves and every feasible terminal packing on $G$ with total weights $P, Z, A$,
\begin{equation}\label{eq:terminal-bound}
  B(P + Z + 2A) \le \eta(G), \qquad B = \frac{6}{13}.
\end{equation}
\end{theorem}

We prove Theorem~\ref{thm:packing} by induction on $|V(G)|$. The empty graph ($\eta = 0$) and any graph with $\eta(G) = \infty$ are immediate. Given $G$ with $0 < \eta(G) < \infty$, first exhaust all deletable edges: this changes neither the vertex set, nor the set of available labelled triangles, nor the capacities $c_i$, while weakly decreasing $\eta(G)$. Thus we assume every edge of $G$ is explodable.

Maximize the linear objective $P + Z + 2A$ over the nonempty bounded polytope of feasible terminal packings on $G$, and fix an \emph{extreme optimal packing}. By extremality, the positive columns restricted to the tight item rows (those whose total load equals $c_i$) are linearly independent; otherwise a nonzero vector in their kernel would give a small two-sided feasible perturbation (preserving nonnegativity of positive variables and all slack capacity constraints). In particular, distinct positive columns have distinct item supports.

\begin{lemma}[Dynamic-capacity batch loss]\label{lem:batch-loss}
Suppose a finite sequence of legal moves from $G$ performs $q \ge 1$ explosions and reaches a graph $G'$, and let $U$ be a set of items hitting every vertex removed from $G$. Then the decrease in optimal terminal packing value from $G$ to $G'$ is at most
\begin{equation}\label{eq:batch-loss}
  \Delta_{\mathrm{pack}} \le c(U)
  - \sum_{\substack{\text{fully hit pairs}\\\text{and triangles}}} \text{weight}
  - \sum_v (|v \cap U| - 1)_+ z_v,
\end{equation}
where $c(U) := \sum_{i\in U} c_i$ is evaluated using the \emph{starting} capacities of $G$ and $(x)_+ := \max(x,0)$. If the right-hand side of~\eqref{eq:batch-loss} is at most $q/B$, then~\eqref{eq:terminal-bound} holds for $G$ by induction.
\end{lemma}

\begin{proof}
Modify the fixed extreme optimal packing $X$ on $G$ to a packing $Y$ on $G'$ as follows: keep every column avoiding $U$; replace every triangle $T$ with $|T \cap U| = 1$ by its single surviving pair $T \setminus U$ of the same player label with weight $t_T$ (adding to any existing weight on that pair); and drop all other columns meeting $U$. Every required vertex in $Y$ avoids $U$ and therefore survives in $G'$. No item load increases, and capacities satisfy $c_i^{\mathrm{old}} \le c_i^{\mathrm{new}}$, so $Y$ is feasible for $G'$.

When a column has $h$ items in $U$, charging $c(U)$ charges at least $h$ per unit of its weight. Its actual objective loss per unit is:
\begin{itemize}
  \item $0, 1, 1$ for $h = 0, 1, 2$ on a pair (excess charge $1$ when $h=2$, i.e., fully hit);
  \item $0, 1, 2, 2$ for $h = 0, 1, 2, 3$ on a triangle (excess charge $1$ when $h=3$, i.e., fully hit);
  \item $0$ for $h=0$ and $1$ for $h \ge 1$ on a larger vertex $v$ (excess charge $(h-1)_+$).
\end{itemize}
Subtracting these exact excess charges from $c(U)$ gives~\eqref{eq:batch-loss}. Since the new optimum on $G'$ is at least the value of $Y$, if $\Delta_{\mathrm{pack}} \le q/B$ then $\eta(G) \ge q + \eta(G') \ge q + B(\mathrm{opt}(G) - \Delta_{\mathrm{pack}}) \ge B\,\mathrm{opt}(G)$ by the induction hypothesis.
\end{proof}

Henceforth we assume no batch has right-hand side of~\eqref{eq:batch-loss} at most $q/B$ (starting every batch test from the same reduced graph $G$).

\subsection{Spoke-and-omission procedures and pair/triangle estimates}

Consider a collection of mutually nonadjacent pairs $ij$ sharing a common center item $i$; keep at most one pair per distinct outer item $j$. We process uncovered outer items $j$ one by one using directional forcing (Lemma~\ref{lem:elem}(2)) through $j$. Each remaining needed spoke $ij$ survives earlier successful steps because earlier chosen spokes are nonadjacent to it and their neighbors miss both $i$ and every still-uncovered outer item. Each successful explosion through $j$ adds at most $2$ to the cover capacity (the neighbor's private part $\le 1$ plus $c_j \le 1$), while $c_i$ is charged at most once overall. If an omission occurs on step $q$, the $q$-th neighbor contains $i$, so the $q$ neighbors alone cover the batch at total capacity at most $2q \le q/B$, finishing by Lemma~\ref{lem:batch-loss}.

Therefore, in the absence of a paying batch, no omission occurs and all $q$ actual explosions succeed, costing at most $1 + 2q$ (even before counting capacity deficits $1 - c_x$). Subtracting $q/B = 13q/6$, the total saving (from capacity deficits plus fully hit weights in~\eqref{eq:batch-loss}) required to pay is
\begin{equation}\label{eq:spoke-savings}
  1 + 2q - \frac{q}{B} = 1 - \frac{q}{6} \qquad (q = 1, 2, 3, 4, 5, 6),
\end{equation}
explicitly $5/6, 2/3, 1/2, 1/3, 1/6, 0$. In particular, $6$ actual explosions always pay with zero saving, and $5$ actual explosions require only $1/6$ in savings. Note that a single neighbor may cover multiple outer items, reducing the actual explosion count $q$; the estimates below account explicitly for all shorter completions and conflicts.

\begin{lemma}[Pair and triangle batch bounds]\label{lem:pair-tri}
Assuming no batch pays on $G$:
\begin{enumerate}
  \item For a positive pair $ij$ of weight $p$, and (in the second and third lines) a second positive pair $ik$ of weight $w$,
  \begin{equation}\label{eq:pair-bounds}
    \begin{aligned}
      p &< c_i + c_j - \frac{7}{6}, \\
      p + w &< c_i - \frac{1}{6}, \\
      p + w &< c_i + c_j + c_k - \frac{13}{6}
        \qquad\text{if } p + w \ge \frac{1}{3} \text{ or } \max(c_j, c_k) = 1.
    \end{aligned}
  \end{equation}
  \item For a positive triangle $T$ of weight $t$, a positive pair $ij$ of weight $p$ with $i \in T$, and a second distinct positive triangle $T'$ of weight $u$ intersecting $T$ at $i$,
  \begin{equation}\label{eq:tri-bounds}
    \begin{aligned}
      t + \sum_{x \in T} (1 - c_x) &< \frac{2}{3}, \\
      t + p &< c_i + c_j - \frac{4}{3}, \\
      t + u &< \frac{2}{3} \qquad\text{and}\qquad t + u < c_i - \frac{1}{3}.
    \end{aligned}
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Exploding $ij$ adds a private part of capacity $\le 1$ and saves $p$, giving $c_i + c_j + 1 - p > 13/6$, the first bound. For two pairs $ij, ik$: if they are adjacent, exploding that single edge covers $\{i,j,k\}$ and saves $p + w$, giving $c_i + c_j + c_k - (p+w) > 13/6$, which implies both remaining bounds. If they are nonadjacent, run the spoke procedure on $ij, ik$. Two successful explosions cover $\{i,j,k\}$ plus two private parts ($\le 2$), giving $c_i + c_j + c_k + 2 - (p+w) > 13/3$, which is even stronger than $c_i + c_j + c_k - 13/6$. If the first neighbor through $j$ also contains $k$: when that neighbor is a pair $jk$, the cover is $\{i,j,k\}$ as in the adjacent case; when that neighbor is larger, both $j$ and $k$ are nonunit and the neighbor has value $< 3/2$ (since $\nu(w) < 3/2$ for $|w| \ge 3$ by~\eqref{eq:bundle-val}), giving $c_i + 3/2 - (p+w) > 13/6$, i.e., $p + w < c_i - 2/3 \le 1/3$ (and $< c_i - 1/6$). This yields all three lines of~\eqref{eq:pair-bounds}.

(2) Forcing two explosions on $T$ (Lemma~\ref{lem:elem}(4)) uses capacity at most $c(T) + 2 = 5 - \sum_{x\in T}(1-c_x)$ and saves $t$, giving the first line of~\eqref{eq:tri-bounds}. For the second line, if $j \in T$ then the same two explosions save $t + p$, giving $c_i + c_j + 3 - (t+p) > 13/3$. If $j \notin T = iab$: if $ij$ is adjacent to a triangle pair, say $ia$, explode that edge; the opposite pair $ab$ survives by label and disjointness from $ij$, and forcing at $ab$ uses total capacity $\le c(T) + c_j + 1 \le c_i + c_j + 3$ in two steps, saving $t + p$. If $ij$ conflicts with neither $ia$ nor $ib$, run the spoke procedure on $ij, ia, ib$ starting through $j$. The first neighbor through $j$ cannot contain both $a$ and $b$ (since $ab$ is a pair, contradicting minimality). Thus $q \in \{2,3\}$ successes complete both columns while saving $t + p$ and both deficits $(1-c_i)$ and $(1-c_j)$, giving $1 + 2q - (1-c_i) - (1-c_j) - (t+p) > 13q/6$, whence $t + p < c_i + c_j - 4/3$ for both $q=2,3$.

For two distinct intersecting positive triangles $T, T'$ with $i \in T \cap T'$: if no pair of $T$ is adjacent to any pair of $T'$, run the spoke procedure from center $i$ on all distinct outer items of $T \cup T'$. The first neighbor misses the companion outer item in its own triangle (by Lemma~\ref{lem:elem}(3)), so completion takes $q \in \{2,3,4\}$ steps, saving $t + u$ and $(1-c_i)$ against~\eqref{eq:spoke-savings} and yielding $t + u < c_i - q/6 \le c_i - 1/3 \le 2/3$.

If there is a conflict edge between a pair of $T$ and a pair of $T'$, name its endpoints $ab \in T$ and $ax \in T'$ in $T = abc$ and $T' = axy$. By the inherited complete-family edge restriction (Lemma~\ref{lem:elem}(3)), $x \neq c$ and $b \neq y$. Explode $ab$ with $ax$ (covering $\{a,b,x\}$). Both opposite pairs $bc$ and $xy$ survive by their labels and disjointness from the opposite endpoint, even when $c = y$. Apply directional forcing to $bc$ through $c$:
\begin{itemize}
  \item Omission of $c$ adds at most $1$ (since $b$ is already paid), costing $\le 4 \le 2/B$ in two steps.
  \item If the neighbor through $c$ covers $y$ (including the case $y = c$), both triangles are fully hit in two steps.
  \item If $xy$ is removed while $y$ stays uncovered (so $y \neq c$ and $bc$ is nonadjacent to $xy$), the neighbor through $c$ must contain the already-paid item $x$ and adds at most $1$, giving $\le 4 \le 2/B$ in two steps.
  \item Otherwise $xy$ survives with $y$ uncovered; apply directional forcing to $xy$ through $y$. With $x$ already paid, omission adds at most $1$ (total $\le 6 \le 3/B$ in three steps), while success completes both triangles in three steps.
\end{itemize}
In every completed branch, any common item $i \in T \cap T'$ is either $a$ (paid at step 1) or $c = y$ (where the second neighbor through $c$ costs $\le c_c + 1$). Thus the total cover capacity is at most $c_i + 2q$ for $q \in \{2,3\}$, saving $t + u$ and giving $t + u < c_i - q/6 \le c_i - 1/3 \le 2/3$.
\end{proof}

\subsection{Exceptional triangles}

Call a triangle \emph{ordinary} if all three of its items are unit, and \emph{exceptional} if it contains a nonunit item. By Lemma~\ref{lem:term-vals}(2),(4), any nonunit item $i$ in a triangle $T$ lies in $(1/3, 2/3)$; hence the other two items of $T$ each exceed $4/3 - 2/3 = 2/3$ and must be unit (since every larger vertex containing a triangle item has all items in $(1/3, 2/3)$). Thus an exceptional triangle has \emph{exactly one} nonunit item.

\begin{lemma}[Exceptional triangle--triple bound]\label{lem:exceptional}
Let $T$ be an exceptional positive triangle of weight $t$ with unique nonunit item $i$ of capacity $a = c_i \in (1/3, 2/3)$. Then for \emph{every} current larger vertex $v$ containing $i$ (whether $z_v > 0$ or $z_v = 0$),
\begin{equation}\label{eq:exceptional}
  t + 2z_v < \nu(v) - \frac{4}{3} \le \min\!\left(a - \frac{1}{3},\, \frac{2}{3} - a\right) \le \frac{1}{6}.
\end{equation}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:term-vals}(4), $v$ is a triple with all three items in $(1/3, 2/3)$, so $v$ is disjoint from the two unit outer items of $T$. If $v$ is adjacent to a pair of $T$ (necessarily through $i$), explode that edge and complete the opposite unit pair of $T$: the cover uses $v$ (capacity $\nu(v)$), the two outer unit items ($2$), and one private part ($\le 1$), saving $t + 2z_v$ (the full triangle plus $|v \cap U| - 1 = 2$ for the triple $v$) in~\eqref{eq:batch-loss}. Since $2/B = 13/3$, unaffordability gives $t + 2z_v < \nu(v) + 3 - 13/3 = \nu(v) - 4/3$. Dropping $i$ from $v$ gives $\nu(v) < 1 + a$, and since each of the two other items $j \in v - i$ satisfies $a + j < 1$ by minimality of $v$, we also have $\nu(v) < a + 2(1-a) = 2 - a$. Thus $\nu(v) - 4/3 \le \min(a - 1/3, 2/3 - a) \le 1/6$.

Otherwise $v$ is nonadjacent to both spokes of $T$ at $i$. Process those two spokes through their unit outer items. Because the outer items are unit, their neighbors are pairs (any larger vertex through an outer item would make it nonunit), and by Lemma~\ref{lem:elem}(3) the first neighbor misses the second outer item. If either neighbor contains an item of $v - i$, that item is nonunit with capacity $< 2/3$ and distinct from $i$, so the two capacity deficits at $i$ and that item exceed $1/3 + 1/3 = 2/3$, paying in two steps by~\eqref{eq:spoke-savings}. If both neighbors miss $v - i$, then $v$ survives both explosions; force an explosion at $v$. Counting the whole triple $v$ once ($\nu(v) < 3/2$), the four items of the two pair neighbors ($\le 4$), and the final private part ($\le 1$) gives total capacity $< 3/2 + 5 = 13/2 = 3/B$ in three steps, paying unconditionally.
\end{proof}

% ============================================================================
\section{Joint tree assignment and global incidence accounting}\label{sec:rank}
% ============================================================================

\subsection{ABM Gram masses and simultaneous tree assignment}

We apply the ABM bound (Proposition~\ref{prop:topo}(3)) to $G$ using the ordinary item-incidence Gram matrix $K_{uv} := |u \cap v|$ (the Gram matrix of $0/1$ item-incidence vectors of vertices of $G$). Notice that $K$ is entrywise nonnegative and $K_{uv} \ge 1$ on every edge $uv \in E(G)$.

Assign vertex masses on $V(G)$ from our fixed extreme optimal packing as follows:
\begin{itemize}
  \item Give each positive pair vertex $ij$ mass $\frac{1}{2}p_{ij}$.
  \item Give each of the three pair vertices of a positive triangle $T$ mass $\frac{1}{4}t_T$.
  \item Give each positive larger vertex $v$ mass $\rho_v z_v$, where $\rho_v = 3/5$ if $v$ is a triple containing an item of value $> 2/3$, and $\rho_v = 2/3$ for all other larger vertices.
\end{itemize}
Add contributions if a triangle pair coincides with a positive pair vertex.

\begin{lemma}[ABM feasibility and incidence-coefficient floors]\label{lem:gram}
The vertex mass vector $p$ above satisfies $Kp \le \one$. In units of $\frac{1}{2} - B = \frac{1}{26}$, the surplus of $\sum_{v} p_v$ over $B(P + Z + 2A)$ is
\begin{equation}\label{eq:abm-surplus}
  26\Bigl(\sum_{v \in V(G)} p_v - B(P + Z + 2A)\Bigr)
  = P + \sum_v 26(\rho_v - B) z_v - \frac{9}{2}A.
\end{equation}
Moreover, distributing the available larger-column coefficient $26(\rho_v - B)$ over incidences $i \in v$ via the coefficients $\gamma_{vi}$ in Table~\ref{tab:gamma} satisfies $\sum_{i \in v} \gamma_{vi} \le 26(\rho_v - B)$ for every larger vertex $v$, and respects the capacity-bin floors
\begin{equation}\label{eq:gamma-floors}
  \gamma_{vi} \ge \underline{\gamma}(c_i) :=
  \begin{cases}
    27/40 & \text{if } c_i \in (0, 1/3], \\
    3/2   & \text{if } c_i \in (1/3, 1/2], \\
    16/9  & \text{if } c_i \in (1/2, 2/3], \\
    9/4   & \text{if } c_i \in (2/3, 1).
  \end{cases}
\end{equation}
\end{lemma}

\begin{table}[t]
\centering
\caption{ABM multipliers $\rho_v$ and distributed incidence coefficients $\gamma_{vi}$ for larger vertices.}\label{tab:gamma}
\begin{tabular}{@{}lccc@{}}
\toprule
Larger vertex $v$ & $\rho_v$ & $26(\rho_v - B)$ & Incidence coefficients $\gamma_{vi}$ ($i \in v$) \\
\midrule
Triple with an item $> 2/3$ & $3/5$ & $18/5$ & $9/4$ on item $>2/3$, \; $27/40$ elsewhere \\
Other triple & $2/3$ & $16/3$ & $16/9$ on all three items \\
Size $4$ & $2/3$ & $16/3$ & $16/9$ on items $>1/3$, \; $27/40$ elsewhere \\
Size $5$ & $2/3$ & $16/3$ & $3/2$ on items $>1/3$, \; $27/40$ elsewhere \\
Size $6$ & $2/3$ & $16/3$ & $8/9$ on all six items \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}
The $u$-th entry of $Kp$ equals $\sum_{i \in u} \mu_i$, where $\mu_i$ is the total mass on vertices containing item $i$. Every triangle contributes $2 \cdot \frac{1}{4}t_T = \frac{1}{2}t_T$ at each of its items. At a unit item ($c_i = 1$), only pairs and triangles occur, so $\mu_i \le \frac{1}{2}$. At a nonunit item $i$, every column through $i$ has multiplier $\le 1/2$ except larger vertices with multiplier $\rho_v$: if $c_i > 2/3$, every larger vertex through $i$ is a triple of the first type with $c_i < 5/6$ (Lemma~\ref{lem:term-vals}(1)), so $\mu_i \le \rho_v c_i < \frac{3}{5}\cdot\frac{5}{6} = \frac{1}{2}$; if $c_i \le 2/3$, then $\mu_i \le \frac{2}{3}c_i \le \frac{4}{9} < \frac{1}{2}$. Thus every pair row $u$ has $(Kp)_u = \mu_i + \mu_j \le 1$, and every larger vertex $u$ (whose items are all nonunit) has $(Kp)_u \le \frac{2}{3}\nu(u) < 1$ since $\nu(u) < 3/2$ by~\eqref{eq:bundle-val}.

Since $\sum_v p_v = \frac{1}{2}P + \frac{3}{4}A + \sum_v \rho_v z_v$, dividing $\sum_v p_v - B(P + Z + 2A)$ by $\frac{1}{2} - B = \frac{1}{26}$ gives~\eqref{eq:abm-surplus} (with $26(\frac{3}{4} - \frac{12}{13}) = -\frac{9}{2}$). In Table~\ref{tab:gamma}: for a triple with an item $> 2/3$, the other two items are $< 1/3$ by minimality, and $9/4 + 2(27/40) = 18/5$. For another triple, all items are $\le 2/3$ and $3(16/9) = 16/3$. For sizes $4$ and $5$, at most two items can exceed $1/3$ (three would give a proper subset $> 1$), size $5$ has all items $< 1/2$ (Lemma~\ref{lem:term-vals}(1)), and both $2(16/9) + 2(27/40) = 883/180 \le 16/3$ and $2(3/2) + 3(27/40) = 201/40 \le 16/3$. For size $6$, all items are $< 1/3$, $6(8/9) = 16/3$, and $8/9 > 27/40$. Hence~\eqref{eq:gamma-floors} holds in every bin.
\end{proof}

We now state the key linear-algebraic tool that simultaneously assigns trees to all non-pair positive columns.

\begin{lemma}[Simultaneous tree assignment]\label{lem:assignment}
Consider the graph $F_{\mathrm{pair}}$ on the items whose edges are the positive pair columns (including isolated items).
\begin{enumerate}
  \item Restricted to the tight item rows, the orthogonal complement of the column space of the positive pair incidence matrix has a basis consisting of alternating $\pm 1$ sign vectors supported on the connected components of $F_{\mathrm{pair}}$ that are bipartite and consist solely of tight items, one vector per such component. Moreover, every such all-tight bipartite component is a tree.
  \item Evaluating \emph{all} positive triangles and \emph{all} positive larger columns against these sign basis vectors produces a matrix of full column rank.
  \item Consequently, there exists an injection assigning every positive triangle and every positive larger column a distinct all-tight bipartite tree of $F_{\mathrm{pair}}$ that contains at least one item of that column.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $P_0$ be the incidence matrix of positive pair columns restricted to the tight item rows. A vector $w$ on the tight items satisfies $P_0^\top w = 0$ if and only if $w_i + w_j = 0$ for every positive pair $ij$ (extending $w$ by $0$ on all slack items). Hence on any connected component of $F_{\mathrm{pair}}$, values must alternate in sign across every pair edge; any slack item or odd cycle forces $w$ to vanish identically on that component. Conversely, each all-tight bipartite component $K$ supports a unique (up to scaling) alternating $\pm 1$ sign vector $s_K$. Such a component $K$ cannot contain an even cycle, because the edges of an even cycle with alternating $\pm 1$ weights would form a nontrivial linear dependence among the positive pair columns on all rows, contradicting extremality. Thus every all-tight bipartite component is a tree.

(2) Let $H_0$ be the tight-row incidence matrix of \emph{all} positive triangles and \emph{all} positive larger columns combined, and let $S_0$ be the matrix whose rows are the sign vectors $s_K$ from (1). If $S_0 H_0 x = 0$ for some vector $x$, then $H_0 x \in (\ker P_0^\top)^\perp = \im(P_0)$, so $H_0 x = P_0 y$ for some $y$. By linear independence of $[P_0 \; H_0]$ (extremality of the packing), we must have $x = 0$. Therefore $S_0 H_0$ has full column rank.

(3) Choose a nonsingular square submatrix of $S_0 H_0$ of size equal to the number of columns of $H_0$. Some term in its determinant expansion is nonzero, pairing each column of $H_0$ bijectively with a distinct row $s_K$ of $S_0$ such that $(s_K, h) \neq 0$, which in particular guarantees that the assigned tree $K$ contains at least one item of the column $h$.
\end{proof}

Root each assigned tree at one item of its assigned column. Call trees assigned to positive triangles \emph{triangle trees} and trees assigned to positive larger columns \emph{auxiliary trees}. All assigned trees are pairwise vertex-disjoint.

For each item $i$, write $p_i, r_i, z_i$ for the total loads of positive pairs, triangles, and larger columns at $i$, and $k_i$ for the number of positive triangles containing $i$. Set $C := 3/2$, and define the row potential
\begin{equation}\label{eq:D-def}
  D_i := \frac{1}{2}p_i + \sum_{v \ni i} \gamma_{vi} z_v + \sum_{\substack{T \ni i \\ t_T > 0}} \Bigl(C - \frac{3}{2}t_T\Bigr).
\end{equation}
Every term in $D_i$ is nonnegative since $t_T < 2/3$ by~\eqref{eq:tri-bounds}. Let $n$ be the number of positive triangles. Summing~\eqref{eq:D-def} over all items $i$ counts each pair twice, each larger incidence once, and each triangle transfer $C - \frac{3}{2}t_T$ three times, so by Lemma~\ref{lem:gram}:
\[
  \sum_i D_i - 3Cn
  = P + \sum_v \Bigl(\sum_{i\in v}\gamma_{vi}\Bigr) z_v - \frac{9}{2}A
  \le 26\Bigl(\sum_{v \in V(G)} p_v - B(P + Z + 2A)\Bigr).
\]
Hence by Proposition~\ref{prop:topo}(3), to prove Theorem~\ref{thm:packing} it suffices to prove
\begin{equation}\label{eq:global-target}
  \sum_i D_i \ge 3Cn = \frac{9}{2}n.
\end{equation}
Note why $C = 3/2$ is canonical: over the $n$ triangle trees, pooling all three incidences of each triangle cancels the constant $3C$ per triangle tree, while on a tight unit row with four triangles and zero pair load, $4C - 3/2 = 3C$ matches the target exactly.

All items inside assigned trees are tight. At a tight unit row, $z_i = 0$ and $p_i = 1 - r_i$, so
\begin{equation}\label{eq:D-unit}
  D_i = \frac{1}{2} + C k_i - 2r_i.
\end{equation}
At a nonunit row, every positive triangle $T \ni i$ has $t_T < 1/6$ by Lemma~\ref{lem:exceptional}, so its transfer per unit weight is $(C - \frac{3}{2}t_T)/t_T > 15/2 > 9/4$ (exceeding every floor in~\eqref{eq:gamma-floors}). For any row with $k_i \ge 2$, summing the pairwise bounds $t_T + t_{T'} < 2/3$ (and $< c_i - 1/3$ at a nonunit row) over all $\binom{k_i}{2}$ pairs counts each weight $k_i - 1$ times, giving
\begin{equation}\label{eq:tri-load-sum}
  r_i < \frac{k_i}{3}, \qquad\text{and}\qquad r_i < \frac{k_i}{2}\Bigl(c_i - \frac{1}{3}\Bigr) \quad\text{(for $k_i \ge 2$ at a nonunit row)}.
\end{equation}

\subsection{Branch potential estimates}

For a nonroot item $j$ in any assigned tree with parent edge of weight $p$, let $F_j$ be the sum of $D_x$ over the descendant subtree rooted at $j$ (including $j$), and define the net contribution $A_j := F_j - p/2$.

\begin{lemma}[Branch potentials]\label{lem:branch}
For every nonroot item $j$ with parent edge weight $p$:
\begin{equation}\label{eq:branch-main}
  \begin{aligned}
    F_j &\ge \frac{3}{2} - \frac{p}{2} && (j \text{ unit}), \\
    A_j &\ge c_j - p && (1/3 < c_j < 1), \\
    A_j &\ge \frac{27}{40}(c_j - p) && (c_j \le 1/3).
  \end{aligned}
\end{equation}
In particular, $A_j \ge 9/80$ unconditionally. Moreover:
\begin{enumerate}
  \item[(a)] If $j$ is a unit child of a unit parent, then $A_j \ge 1$, and if $p \ge 1/3$ then $F_j \ge 2 - p/2$.
  \item[(b)] If $j$ is a nonunit child of a unit parent with $c_j > 1/3$, then $A_j \ge \underline{\gamma}(c_j)(c_j - p)$ if $j$ is a leaf, $A_j \ge 7/6$ if $j$ has at least one child, and $A_j \ge 3/2$ if $c_j > 2/3$ and $j$ has at least one child.
\end{enumerate}
\end{lemma}

\begin{proof}
We induct upwards on the tree. At any nonunit vertex $j$, let $w_x$ be the weights of its child edges, $g_j := \underline{\gamma}(c_j)$ the floor from~\eqref{eq:gamma-floors}, and $h_j := r_j + z_j = c_j - p - \sum_x w_x$. Subtracting $p/2$ for the parent edge leaves $\frac{1}{2}\sum_x w_x$ at $j$, and each child $x$ supplies $F_x = w_x/2 + A_x$. Since every triangle transfer at a nonunit row exceeds $(15/2)t_T > g_j t_T$ and every larger incidence gets at least $g_j z_v$, we obtain
\begin{equation}\label{eq:nonunit-rec}
  A_j \ge \sum_x w_x + g_j h_j + \sum_x A_x = c_j - p + (g_j - 1)h_j + \sum_x A_x.
\end{equation}
If $c_j > 1/3$ then $g_j \ge 3/2 > 1$, so $A_j \ge c_j - p$. If $c_j \le 1/3$ then $g_j = 27/40 < 1$ and $h_j \le c_j - p$, so $A_j \ge (27/40)(c_j - p)$. Since $c_j - p > 1/6$ by~\eqref{eq:pair-bounds} (as $c_{\mathrm{parent}} \le 1$), every nonunit vertex satisfies $A_j \ge (27/40)(1/6) = 9/80$ (and a unit vertex satisfies $F_j - p/2 \ge 3/2 - p > 1/2 > 9/80$).

Now let $j$ be a unit vertex with $q$ children, $k = k_j$, and $r = r_j$:
\begin{itemize}
  \item $k \ge 3$: By~\eqref{eq:D-unit} and $r \le 1$, $D_j \ge 1/2 + 9/2 - 2 = 3 \ge 3/2 - p/2$.
  \item $k = 2$: By~\eqref{eq:tri-load-sum}, $r < 2/3$, so $D_j > 1/2 + 3 - 4/3 = 13/6 > 2 - p/2$.
  \item $k = 1$: Put $y = r$. We have $p + y < 2/3$ by~\eqref{eq:tri-bounds}, so $q \ge 1$. For each child $x$ with edge weight $w$,~\eqref{eq:tri-bounds} gives $c_x > 1/3 + y + w$, so $c_x > 1/3$ and induction yields $A_x \ge c_x - w > 1/3 + y$ (for a unit child, $A_x \ge 3/2 - w > 5/6 + y > 1/3 + y$). Adding the child half-weights ($\sum w = 1 - y - p$) gives
  \[
    F_j = D_j + \frac{1 - y - p}{2} + \sum_x A_x \ge 1 + C - \frac{5}{2}y - \frac{p}{2} + q\Bigl(\frac{1}{3} + y\Bigr).
  \]
  If $q = 1$, then $1 - y = p + w < 4/3 - 2y$ gives $y < 1/3$; if $q \ge 2$, then $y < 2/3$. Both cases give $F_j \ge 2 - p/2$.
  \item $k = 0$: Here $p + \sum w = 1$, so $F_j = 1 - p/2 + \sum_x A_x$, and we need $\sum_x A_x \ge 1/2$. By~\eqref{eq:pair-bounds}, $q \ge 2$ (as $p < 5/6$ and $p + w < 5/6$). For any child edge $w$ and any other edge $u$ at $j$ with $w + u \ge 1/3$,~\eqref{eq:pair-bounds} gives $c_x > w + u + 1/6$ (since $j$ is unit and $c_{\text{other}} \le 1$), whence $c_x > 1/3$ and $A_x \ge u + 1/6$.
  \begin{itemize}
    \item $q = 2$: Each of the three edges at $j$ exceeds $1/6$ (the other two sum to $< 5/6$), so $w + p > 1/3$ for both children, giving $\sum A_x \ge 2(p + 1/6) > 2/3 > 1/2$.
    \item $q = 3$: For each child $w$, the largest of the three other edges at $j$ is $u \ge (1-w)/3$, so $w + u \ge 1/3$, giving $A_x \ge 1/6$ per child and $\sum A_x \ge 1/2$.
    \item $q = 4$: The two largest of all five weights sum to $\ge 2/5 > 1/3$, and at least one is a child, giving $A_x \ge 1/6$ there and $\ge 9/80$ at each of the other three ($1/6 + 27/80 = 121/240 > 1/2$).
    \item $q \ge 5$: Five children give $\ge 5(9/80) = 9/16 > 1/2$.
  \end{itemize}
\end{itemize}
This proves~\eqref{eq:branch-main}.

(a) If $j$ is a unit child of a unit parent: for $k \ge 1$, we already proved $F_j \ge 2 - p/2$, which also implies $A_j = F_j - p/2 \ge 2 - p > 1$. For $k = 0$, if $p < 1/3$ then~\eqref{eq:branch-main} gives $A_j \ge 3/2 - p > 1$; if $p \ge 1/3$, the unit parent allows the third line of~\eqref{eq:pair-bounds} with $u = p$ at every child $x$ regardless of $w$, giving $A_x \ge p + 1/6 \ge 1/2$ for each of the $q \ge 2$ children, hence $F_j \ge 1 - p/2 + 2(1/2) = 2 - p/2$ and $A_j \ge 2 - p > 1$.

(b) Let $j$ be a nonunit child of a unit parent with $c := c_j > 1/3$. If $j$ is a leaf, $h_j = c - p$ in~\eqref{eq:nonunit-rec} gives $A_j \ge \underline{\gamma}(c)(c - p)$. Suppose $j$ has at least one child $x$ of edge weight $w$. Because $j$'s parent is unit, the third line of~\eqref{eq:pair-bounds} applies to $p$ and $w$ at $j$, yielding $c_x > 7/6 - c + p + w > 1/3 + w$ (as $c < 5/6$), so $A_x \ge 7/6 - c + p$. Plugging into~\eqref{eq:nonunit-rec} gives $A_j \ge (c - p) + (7/6 - c + p) = 7/6$. Now suppose further that $c > 2/3$ (so $\underline{\gamma}(c) = 9/4$):
\begin{itemize}
  \item If $j$ has two or more children, $A_j \ge (c - p) + 2(7/6 - c + p) = 7/3 - c + p > 3/2$ (as $c < 5/6$).
  \item If $j$ has one unit child $x$,~\eqref{eq:branch-main} gives $F_x \ge 3/2 - w/2$, so $w/2 + F_x \ge 3/2$, canceling the outgoing half-weight and giving $A_j \ge 3/2$.
  \item If $j$ has one nonunit child $x$, then $5/6 > c_x > 7/6 - c + p + w$ implies $h_j = c - p - w > 1/3$, so~\eqref{eq:nonunit-rec} gives $A_j \ge 7/6 + (9/4 - 1)(1/3) = 19/12 > 3/2$. \qedhere
\end{itemize}
\end{proof}

\subsection{Unit triangle roots}

\begin{lemma}[Unit triangle roots]\label{lem:unit-root}
Every triangle tree rooted at a unit item $i$ satisfies $\sum_{x \in \mathrm{tree}} D_x \ge 3C = 9/2$.
\end{lemma}

\begin{proof}
Write $k = k_i \ge 1$, $r = r_i$, $y = \max_{T\ni i} t_T$, and $q$ for the number of children of $i$. Since the root pair edges total $1 - r$, summing $D_i$ from~\eqref{eq:D-unit} with the child half-weights and net contributions $A_j$ yields
\begin{equation}\label{eq:unit-root-sum}
  \sum_{x \in \mathrm{tree}} D_x = 1 + Ck - \frac{5}{2}r + \sum_{j=1}^q A_j.
\end{equation}
By~\eqref{eq:tri-bounds}, each child $j$ of edge weight $p$ has $c_j > 1/3 + y + p$. If $j$ is unit, Lemma~\ref{lem:branch} gives $A_j \ge 3/2 - p > 5/6 + y$ (as $p + y < 2/3$). If $j$ is nonunit, Lemma~\ref{lem:branch}(b) gives $A_j \ge \min\{7/6,\; (3/2)(1/3 + y)\}$ (since $c_j > 1/3$ implies $\underline{\gamma}(c_j) \ge 3/2$). Since $5/6 + y \ge (3/2)(1/3 + y)$ for all $y \le 2/3$, every child satisfies
\begin{equation}\label{eq:unit-child-lb}
  A_j \ge m(y) := \min\!\left\{\frac{7}{6},\; \frac{3}{2}\Bigl(\frac{1}{3} + y\Bigr)\right\}.
\end{equation}
We verify $\sum_j A_j \ge 3C - (1 + Ck - \frac{5}{2}r)$ by cases on $k$:
\begin{itemize}
  \item $k \ge 4$: Already $D_i \ge 1/2 + 4C - 2 = 3C$.
  \item $k = 3$: By~\eqref{eq:tri-load-sum}, $r < 1$, so $q \ge 1$ and $y \ge r/3$. We need $\sum A_j \ge \frac{5}{2}r - 1$. If $q \ge 2$,~\eqref{eq:unit-child-lb} gives $\sum A_j \ge 2m(r/3) = \min(7/3, 1+r) \ge \frac{5}{2}r - 1$ for $r \in [0,1]$. If $q = 1$, put $p = 1 - r$; then $c_j > 1/3 + r/3 + p = 4/3 - 2r/3 \ge 2/3$. A unit child gives $3/2 - p$, a nonunit child with children gives $3/2$ (Lemma~\ref{lem:branch}(b)), and a nonunit leaf gives $(9/4)(1/3 + r/3) = 3/2 - 3p/4$. All three are at least $\frac{3}{2} - \frac{5}{2}p = \frac{5}{2}r - 1$.
  \item $k = 2$: Here $r < 2/3$ and $y \ge r/2$. We must have $q \ge 2$, since one pair would have $p + y \ge 1 - r + r/2 = 1 - r/2 > 2/3$, contradicting~\eqref{eq:tri-bounds}. We need $\sum A_j \ge \frac{1}{2} + \frac{5}{2}r$. On $0 \le r \le 1/3$, $2m(r/2) = 1 + \frac{3}{2}r \ge \frac{1}{2} + \frac{5}{2}r$. On $1/3 < r < 2/3$, every child has $c_j > 1/3 + r/2 > 1/2$, so $\underline{\gamma}(c_j) \ge 16/9$, giving each child at least $\min\{7/6,\; 5/6 + r/2,\; (16/9)(1/3 + r/2)\}$; twice each of these three affine functions is $\ge \frac{1}{2} + \frac{5}{2}r$ at both endpoints $r = 1/3$ and $r = 2/3$, hence throughout.
  \item $k = 1$: Here $r = y$, and $q \ge 2$ since $p + y < 2/3$. We need $\sum A_j \ge 2 + \frac{5}{2}y$.
  \begin{itemize}
    \item $q \ge 4$: $4m(y) \ge 2 + \frac{5}{2}y$ on $0 \le y \le 2/3$.
    \item $q = 3$: Since $1 - y = \sum p_j < 3(2/3 - y)$, we have $y < 1/2$. On $1/4 \le y < 1/2$, $3m(y) \ge 2 + \frac{5}{2}y$. On $0 \le y < 1/4$, the two largest child weights sum to at least $\frac{2}{3}(1-y) \ge 1/2$, so by~\eqref{eq:pair-bounds} their capacities sum to $> 1/2 + 7/6 = 5/3 = 2(5/6)$, forcing at least one of them to be unit (as nonunit capacities are $< 5/6$). By Lemma~\ref{lem:branch}(a), that unit child contributes $A_j \ge 1$, and $1 + 2m(y) \ge 2 + \frac{5}{2}y$ on $[0, 1/4]$.
    \item $q = 2$: Here $1 - y < 5/6$ (from~\eqref{eq:pair-bounds}) and $1 - y < 2(2/3 - y)$ (from~\eqref{eq:tri-bounds}), giving $1/6 < y < 1/3$. Each child weight satisfies $p_1 = (1-y) - p_2 > (1-y) - (2/3 - y) = 1/3$, and similarly $p_2 > 1/3$. Thus both capacities exceed $1/3 + y + 1/3 > 5/6$, forcing both children to be unit. By Lemma~\ref{lem:branch}(a), $F_j \ge 2 - p_j/2$ for both, so $\sum A_j \ge 4 - (p_1 + p_2) = 4 - (1 - y) \ge 2 + \frac{5}{2}y$. \qedhere
  \end{itemize}
\end{itemize}
\end{proof}

\subsection{Auxiliary trees and nonunit triangle roots}

To close triangle trees rooted at a nonunit item, we harvest the surplus of the auxiliary trees assigned to positive triples incident to that root.

\begin{lemma}[Auxiliary-tree surplus and two-recipient split]\label{lem:aux}
Let $v$ be any positive triple meeting a positive triangle at a nonunit item.
\begin{enumerate}
  \item The auxiliary tree assigned to $v$ by Lemma~\ref{lem:assignment} has total potential
  \begin{equation}\label{eq:aux-supply}
    \sum_{x \in \mathrm{aux}(v)} D_x \ge \frac{1}{2} + 3z_v.
  \end{equation}
  \item At most two distinct triangle-tree roots can belong to $v$. Awarding each triangle-tree root $i \in v$ a share of $\frac{1}{4} + \frac{3}{2}z_v$ spends each auxiliary tree at most once.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By Lemma~\ref{lem:exceptional}, $\nu(v) > 4/3 + 2z_v$ and $z_v < 1/12$. Let $r$ be the root of $\mathrm{aux}(v)$; since $r \in v$ and the other two items of $v$ have sum $< 1$, the capacity $b := c_r$ satisfies $b > 1/3 + 2z_v$. If $r$ has no children in $\mathrm{aux}(v)$, its load $b$ is entirely non-pair load at capacity $b > 1/3$, so~\eqref{eq:gamma-floors} gives $D_r \ge \frac{3}{2}b > \frac{1}{2} + 3z_v$. If $r$ has a child $j$ of edge weight $w$, then by~\eqref{eq:pair-bounds} we have $c_j > 7/6 - b + w > 1/2 + w$ (since $b < 2/3$), so Lemma~\ref{lem:branch} gives $A_j \ge 7/6 - b$. Including all pair halves and non-pair loads at $r$ (total at least $b$) gives total potential $\ge b + (7/6 - b) = 7/6 > 1/2 + 3(1/12) > 1/2 + 3z_v$.

(2) Because $v$ has size $3$ and its own root $r \in v$ lies in $\mathrm{aux}(v)$---which is disjoint from every triangle tree---at most two of the three items of $v$ can be roots of triangle trees. Splitting~\eqref{eq:aux-supply} into two equal shares of $\frac{1}{4} + \frac{3}{2}z_v$ therefore never overspends $\mathrm{aux}(v)$, and every item of $\mathrm{aux}(v)$ is disjoint from the triangle trees receiving those shares.
\end{proof}

\begin{lemma}[Nonunit triangle roots]\label{lem:nonunit-root}
Every triangle tree rooted at a nonunit item $i$, augmented by the auxiliary-tree shares of Lemma~\ref{lem:aux}(2) from positive triples containing $i$, supplies at least $3C = 9/2$.
\end{lemma}

\begin{proof}
Let $a := c_i \in (1/3, 2/3)$, write $k = k_i \ge 1$, $r = r_i$, $y = \max_{T\ni i} t_T$, and $q$ for the number of children of $i$. Let $z := z_i$ be the total larger-column load at $i$ and $n_v$ the number of positive larger columns containing $i$. By Lemma~\ref{lem:term-vals}(4), every such column is a triple with all items in $(1/3, 2/3)$, so its incidence coefficient at $i$ is $\gamma_{vi} = 16/9$ (Table~\ref{tab:gamma}). Together with the auxiliary shares from Lemma~\ref{lem:aux}(2), these triples contribute at least
\[
  \Bigl(\frac{16}{9} + \frac{3}{2}\Bigr) z + \frac{n_v}{4} \ge 3z + \frac{n_v}{4}.
\]
By Lemma~\ref{lem:exceptional}, every positive triple $v \ni i$ satisfies $z_v < 1/12$ and $2z_v < \min(a - 1/3, 2/3 - a) - y$.

Each child $j$ of edge weight $p$ has $p < a - 1/3 - y$ and capacity $c_j > 4/3 - a + y + p > 2/3$ by~\eqref{eq:tri-bounds}. We claim
\begin{equation}\label{eq:nonunit-child-lb}
  A_j \ge \frac{5}{3} - a + y.
\end{equation}
For a unit child, $A_j \ge 3/2 - p > 3/2 - (a - 1/3 - y) = 11/6 - a + y > 5/3 - a + y$. For a nonunit child, if $j$ has a further child $x$ of weight $w$, then~\eqref{eq:pair-bounds} with $c_j < 5/6$ gives $c_x > 7/6 - c_j + w > 1/3 + w$, so $A_x \ge 1/3$ and~\eqref{eq:nonunit-rec} gives $A_j \ge (c_j - p) + 1/3 > 5/3 - a + y$; if $j$ is a leaf, $\underline{\gamma}(c_j) = 9/4$ gives $A_j \ge \frac{9}{4}(c_j - p) \ge (c_j - p) + \frac{5}{4}\cdot\frac{2}{3} > 5/3 - a + y$.

Since the root pair edges total $a - r - z$, adding both halves of the root pair edges, the triangle transfers $Ck - \frac{3}{2}r$, the triple contribution $3z + n_v/4$, and~\eqref{eq:nonunit-child-lb} shows that to reach $3C$ it suffices to verify
\begin{equation}\label{eq:nonunit-target}
  a - \frac{5}{2}r + 2z + \frac{n_v}{4} + q\Bigl(\frac{5}{3} - a + y\Bigr) \ge (3 - k)C.
\end{equation}
Equivalently, when $q = 0$, discarding the zero pair weight we may directly verify $3z + n_v/4 \ge (3 - k)C + \frac{3}{2}r$. We check all cases:
\begin{itemize}
  \item $k \ge 4$: Triangle transfers alone give $4C - \frac{3}{2}r \ge 4C - \frac{3}{2}a > 3C$.
  \item $k = 3$: By~\eqref{eq:exceptional}, $r < 3(1/6) = 1/2$. If $q \ge 1$, then~\eqref{eq:nonunit-target} follows from $5/3 - \frac{5}{2}r > 0$. If $q = 0$, then~\eqref{eq:tri-load-sum} gives $z = a - r > a - \frac{3}{2}(a - 1/3) = \frac{1}{2} - \frac{a}{2} > 1/6$; since $z_v < 1/12$, we have $n_v \ge 3$, so $3z + n_v/4 > 1/2 + 3/4 = 5/4 > \frac{3}{2}(1/2) > \frac{3}{2}r$.
  \item $k = 2$: Here $r < 1/3$. If $q \ge 2$,~\eqref{eq:nonunit-target} holds since $10/3 - a - \frac{5}{2}r \ge 10/3 - 2/3 - 5/6 = 11/6 > C$. If $q = 1$, $p < a - 1/3 - y$ gives $z = a - r - p > 1/3 + y - r > 1/6$ (as $r - y < 1/6$), so $n_v \ge 3$ and~\eqref{eq:nonunit-target} holds since $5/3 - \frac{5}{2}r + 3/4 > 5/3 - 5/6 + 3/4 > C$. If $q = 0$, $r < a - 1/3$ by~\eqref{eq:tri-bounds} gives $z = a - r > 1/3$, so $n_v \ge 5$ (as $z_v < 1/12$) and $3z + n_v/4 > 1 + 5/4 = 9/4 > C + \frac{3}{2}(1/3) > C + \frac{3}{2}r$.
  \item $k = 1$, $q \ge 1$: Here $r = y < 1/6$.
  \begin{itemize}
    \item $q \ge 3$: $5 - 2a + y/2 > 5 - 4/3 > 2C = 3$.
    \item $q = 2$: Since $p_1 + p_2 < 2(a - 1/3 - y)$, we have $z = a - y - (p_1 + p_2) > 2/3 - a + y$. Each triple has $2z_v < 2/3 - a - y \le 2/3 - a + y < z$, forcing $n_v \ge 3$. Thus~\eqref{eq:nonunit-target} follows from $10/3 - a - y/2 + 3/4 > 10/3 - 2/3 - 1/12 + 3/4 = 10/3 > 2C$.
    \item $q = 1$: Since $p < a - 1/3 - y$, we have $z = a - y - p > 1/3$, so $n_v \ge 5$ and~\eqref{eq:nonunit-target} follows from $5/3 - \frac{3}{2}y + 2z + n_v/4 > 5/3 - 1/4 + 2/3 + 5/4 = 10/3 > 2C$.
  \end{itemize}
  \item $k = 1$, $q = 0$ (isolated nonunit root): Here $z = a - y > 1/3$ (since $y < a - 1/3$ by~\eqref{eq:exceptional}). Write $n := n_v$. By~\eqref{eq:exceptional}, every positive triple $v \ni i$ satisfies $2z_v < \min(a - 1/3,\, 2/3 - a) - y \le \min(z - 1/3,\, 1/6 - y)$, since $a - y = z$ and $\min(a - 1/3,\, 2/3 - a) \le 1/6$. Summing over all $n$ positive triples at $i$ gives
  \[
    2z < n \min\!\left(z - \frac{1}{3},\; \frac{1}{6} - y\right).
  \]
  From $2z < n(z - 1/3)$ we get $n > 2$ and $z > \frac{n}{3(n-2)}$. Substituting into $2z < n(1/6 - y)$ yields
  \[
    n > 2 + \frac{2/3}{1/6 - y} \ge 6 + 24y,
  \]
  since $2/3 - (4 + 24y)(1/6 - y) = 24y^2 \ge 0$. In particular $n \ge 7$ and $y < (n-6)/24$. We compare $3z + n/4$ against the required $2C + \frac{3}{2}y = 3 + \frac{3}{2}y$:
  \begin{itemize}
    \item $n = 7$: $3z + \frac{7}{4} > \frac{7}{5} + \frac{7}{4} = \frac{63}{20} > \frac{49}{16} = 3 + \frac{3}{2}\cdot\frac{1}{24} > 3 + \frac{3}{2}y$.
    \item $n = 8$: $3z + 2 > \frac{4}{3} + 2 = \frac{10}{3} > \frac{25}{8} = 3 + \frac{3}{2}\cdot\frac{2}{24} > 3 + \frac{3}{2}y$.
    \item $n \ge 9$: Using $z > 1/3$ and $y < 1/6$, $3z + \frac{n}{4} > 1 + \frac{9}{4} = \frac{13}{4} > 3 + \frac{3}{2}y$.
  \end{itemize}
\end{itemize}
Every case reaches $3C$, completing the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:packing}]
Summing the potentials $D_i$ over all $n$ pairwise disjoint triangle trees and the assigned auxiliary trees (spending each auxiliary tree at most once by Lemma~\ref{lem:aux}(2), and noting all remaining $D_i$ are nonnegative), Lemmas~\ref{lem:unit-root} and~\ref{lem:nonunit-root} yield $\sum_i D_i \ge 3Cn$, establishing~\eqref{eq:global-target}. By Lemma~\ref{lem:gram} and Proposition~\ref{prop:topo}(3), we conclude $B(P + Z + 2A) \le \sum_v p_v \le \eta(G)$.
\end{proof}

% ============================================================================
\section{Local residual packings}\label{sec:local}
% ============================================================================

For any player $p$ and any set $S \subseteq R_p \setminus (F \cup W_f)$ at the terminal stop $G_*$, let $V(S)$ denote the maximum value of $P + Z + 2A$ achieved by a feasible terminal packing using only player $p$'s columns contained within $S$ (under the terminal capacities $c_i$ of $G_*$).

\begin{proposition}[Local packing bound]\label{prop:local}
If $S \subseteq R_p \setminus (F \cup W_f)$ contains no complete four-set, then
\begin{equation}\label{eq:local}
  V(S) \ge \nu(S) - 1.
\end{equation}
\end{proposition}

\begin{proof}
If $\nu(S) \le 1$, zero weight suffices. Assume $\nu(S) > 1$. Throughout we use $c_i \ge \nu(\{i\})$ (and $c_i = 1$ for unit items). Let $a$ be a largest item in $S$, $P = \{j \in S - a : a + j \ge 1\}$, and $A = S \setminus (P \cup \{a\})$.

\emph{Case 1: $S$ contains a triangle.} Let $a \ge b \ge c$ be the top three items and $E = P \setminus \{b\}$. By Proposition~\ref{prop:mid-stop}(b), $a + \nu(A) < 1$ and $\nu(E) < 1$, so $\nu(S) - 1 < b + \nu(E)$ and it suffices to earn $b + \nu(E)$.
\begin{itemize}
  \item If $E = \{c\}$, assign weight $c$ to triangle $abc$ and weight $b - c \ge 0$ to pair $ab$. The loads are $(b, b, c) \le (a, b, c)$ and the packing value is $2c + (b - c) = b + c$.
  \item If $|E| \ge 2$, by Lemma~\ref{lem:half-stop}(4) a neighbor $w$ of $ac$ through $c$ contains $E$. Since $\nu(E) < 1$, $w$ cannot be a pair, so $w$ is a larger vertex. By Lemma~\ref{lem:term-vals}(3)--(4), every item of $w$ (in particular every $j \in E$) exceeds $1/3$ and $|w| = 3$, so $\nu(w) < 3/2$. Prescribing the edge $ac$--$w$ first in two triangle explosions gives $3/2 + a + b + 1 > 2/B = 13/3$, whence $a + b > 11/6$. Therefore both $a$ and $b$ exceed $5/6$ and are \emph{unit} items (Lemma~\ref{lem:term-vals}(1)). For every $j \in E$, we have $b + j > 5/6 + 1/3 > 1$, so $abj$ is a triangle. Assign weight $j$ to each triangle $abj$ ($j \in E$) and weight $1 - \nu(E) > 0$ to pair $ab$. The loads at $a, b$ are $1 = c_a = c_b$, each $j \in E$ has load $j \le c_j$, and the packing value is $2\nu(E) + (1 - \nu(E)) = 1 + \nu(E) > b + \nu(E)$.
\end{itemize}

\emph{Case 2: $S$ contains no triangle (nested-set construction).}
Set $x := \nu(S) - 1 > 0$. By Proposition~\ref{prop:mid-stop}(a), $\nu(S - a) < 1$, so $x < a$ and every minimal bundle in $S$ contains $a$. If all minimal bundles in $S$ are pairs, then $\nu(S \setminus P) < 1$, so $x < \nu(P)$; packing the pairs $az$ ($z \in P$) up to weight $z$ each until reaching $x$ respects all capacities (load $x < a$ on $a$ and $\le z$ on each $z$).

Suppose $S$ contains a larger minimal bundle. All larger bundles lie in $S' := \{a\} \cup A$ (which has no pairs). Let $v$ be the descending prefix of $S'$ with last item $i$, and $w$ a neighbor of $v$ through $i$; by Lemma~\ref{lem:half-stop}(5), $\nu(S' \setminus w) < 1$ and every item of $S' \cap w$ is at most $i$. For any $b \in v - i$, no bundle can lie in $S' - b$ (it could take at most one item of $w$, worth $\le b$, and the rest from $(S' \setminus w) - b$, totaling $\le \nu(S' \setminus w) < 1$). Thus all larger bundles in $S$ share at least the two items of $v - i$.

Call an item \emph{active} if it belongs to some minimal bundle in $S$. Pick a smallest active item $y_0 \neq a$ and a minimal bundle $u \subseteq S$ containing $y_0$; $u$ must be larger because nonpartners in larger bundles are strictly smaller than every partner. For each $j \in u - a$, take a neighbor $w_j$ of $u$ through $j$. We claim every minimal bundle in $S$ meets $w_j$ \emph{exactly once}: at most once by Lemma~\ref{lem:half-stop}(3); a larger bundle missing $w_j$ would survive exploding $uw_j$ while sharing the two items $v - i$ with $u$, contradicting Lemma~\ref{lem:half-stop}(3); and a pair $az$ missing $w_j$ would survive and force a two-step cover of value $< 2 + j + z + 1 < 4$ (as $j < 1 - a$ and $z \le a$).

Let $I$ consist of $y_0$ together with all active items outside $u$. For any active $t \notin u$, replacing $y_0$ by $t \ge y_0$ in $u$ still reaches value $1$, so some minimal subset of $(u - y_0) \cup \{t\}$ must meet $w_{y_0}$, which is possible only at $t$. Thus the active items in $w_{y_0}$ are precisely $I$, and every minimal bundle in $S$ consists of a unique $t \in I$ together with a subset of $u - y_0$.

For each $j \in u - y_0$, if some minimal bundle using $t \in I$ omits $j$, then \emph{every} minimal bundle using $t$ omits $j$ (vacuous for $j = a$; for $j \neq a$, that bundle must meet $w_j$ at $t$ since $w_j \cap u = \{j\}$, and no bundle takes both $t$ and $j$ from $w_j$). Moreover, replacing $t$ by any $t' \in I$ with $t' \ge t$ still reaches $1$ and yields a minimal bundle omitting $j$ that must contain $t'$. Thus the elements of $I$ whose bundles omit $j$ form an initial segment $I_j \subseteq I$ in descending order of $I$ (with $I_a = \varnothing$). Removing $I$, or removing $I_j \cup \{j\}$, leaves no minimal bundle in $S$, so $x < \nu(I)$ and $x < \nu(I_j) + j$. Choose one minimal bundle $B_t \subseteq S$ per $t \in I$, and pack $B_t$ in descending order of $t \in I$, assigning up to weight $t$ each until total weight reaches $x$. Every $t \in I$ has load $\le t \le c_t$, and every $j \in u - y_0$ has load $\max(0, x - \nu(I_j)) \le j \le c_j$. This proves~\eqref{eq:local}.
\end{proof}

% ============================================================================
\section{Configuration accounting and proofs of Theorem~\ref{thm:main} and Corollary~\ref{cor:radical}}\label{sec:accounting}
% ============================================================================

\begin{proof}[Proof of Theorem~\ref{thm:main} and Corollary~\ref{cor:radical}]
For each retained thin configuration $C'$ in~\eqref{eq:thin-clp}, denote its residual sets at the respective stops by $S_g := C' \setminus W_g$, $S_h := C' \setminus W_h$, $S_t := C' \setminus W_t$ ($t \in T_{\mathrm{sched}}$), with $S_\ell := S_0$ and $S_f := S_{1/6}$. Count the total receipt of $C'$ as the sum of the active prices paid on its covered items $C' \cap W_f$ (each charged at its first appearance in $W$) plus $6V(S_f)$ (since $13B = 6$). We show that every retained configuration earns total receipt at least $13$.

First observe a reusable triangle-split rule: if a triangle $K = \{x, y, z\}$ ($x \ge y \ge z$) is present at any stop $W_{\mathrm{stop}}$ before $W_f$, then the items of $K$ covered after $W_{\mathrm{stop}}$ (each paid at rate $\ge 6$) together with a terminal packing inside $K \setminus W_f$ earn at least $6(y + z)$ (and in fact at least $6$ times the sum of the two smallest items of $K$): count two covered items if $|K \cap W_f| \ge 2$, one covered item plus the smaller item of the surviving pair if $|K \cap W_f| = 1$, or the triangle-and-pair split of Proposition~\ref{prop:local} (Case~1) if $K \cap W_f = \varnothing$.

\emph{Case A: $S_g$ contains a complete four-set $K$.}
\begin{itemize}
  \item \emph{All four items of $K$ survive to $G_*$.} By Lemma~\ref{lem:term-vals}(2),(4), at most one item of $K$ is nonunit (all others are unit) and every item has capacity $> 1/3$. Assigning weight $7/9$ to the triangle omitting the possibly nonunit item and weight $1/9$ to each of the other three triangles gives loads $(1, 1, 1, 1/3)$ and packing value $20/9$, earning $6 \cdot \frac{20}{9} = \frac{40}{3} > 13$.
  \item \emph{At least one item of $K$ is covered after $W_g$.} Counting $3$ covered items directly (if $|K \cap W_f| \ge 3$), $2$ covered items plus the surviving pair at its smaller value (if $|K \cap W_f| = 2$), or $1$ covered item plus the triangle-split on the remaining three items (if $|K \cap W_f| = 1$) earns at least $6V$ for some three items of $K$, exceeding $13$ by Proposition~\ref{prop:first-stop}(a).
\end{itemize}

\emph{Case B: $S_g$ contains no complete four-set.}
Then $S_f \subseteq S_g$ contains no complete four-set, so Proposition~\ref{prop:local} gives $V(S_f) \ge \nu(S_f) - 1$. Since every phase price is at least $6u$, the base receipt is at least
\[
  6\bigl(\nu(C') - 1\bigr) \ge 6(R - 1) = 6(2 + d) = 13 - \delta,
\]
so it suffices either to collect at least $\delta$ in \emph{excess} over $6u$, or to reach $13$ directly. Call a covered item in $C' \cap W_g$ a \emph{discounted first payment} if its value lies in $[u_0, u_2]$, and a \emph{first cap} if $g(u) = H$ (i.e., $u \ge 1 - L/6 > u_2$). Note that discounted first payments and first caps are disjoint:
\begin{itemize}
  \item A discounted first payment has excess at least $\delta - \gamma > L$ and price at least $6u_0 + \delta$.
  \item A first cap has excess $H - 6u \ge H - 6 = \delta - L > \gamma$.
  \item An uncapped, undiscounted $g$-item has excess $(\delta/d)\min(u, d)$.
  \item An $h$-item has excess $(L/d)\min(u, d)$.
  \item An $\ell$-item ($t = 0$) has excess $\frac{1}{2}u = 3eu$ (and both small-item slopes $\delta/d > L/d > 1/2$).
\end{itemize}
We use subadditivity $\sum_i \min(u_i, d) \ge \min(\sum_i u_i, d)$ throughout and split into four exhaustive subcases.

\emph{Subcase B1: At least one discounted first payment $u_* \in C' \cap W_g$.}
Its excess is at least $\delta - \gamma$, so we need only $\gamma$ additional excess (or a direct receipt $\ge 13$). If another item in $C' \cap W_g$ is also discounted or capped, its excess is at least $\min(\delta - \gamma, H - 6) > \gamma$ and we are done.
\begin{itemize}
  \item If $S_g$ has no triangle, then neither does $S_\ell \subseteq S_g$, so $\nu(S_\ell) < 2$ by Proposition~\ref{prop:mid-stop}(a). Since $u_* \le u_2$, the other items covered through $W_\ell$ total more than $3 + d - 2 - u_2 = 1 + d - u_2$ in value. Any $g$- or $h$-item among them of value $\ge d$ supplies at least $L > \gamma$; otherwise all of them have per-unit excess at least $1/2$, supplying more than $\frac{1}{2}(1 + d - u_2) > \gamma$.
  \item If $S_g$ contains a triangle $K$, then every item of $K$ exceeds $1/5$ by Proposition~\ref{prop:first-stop}(d). If some $x \in K$ is covered by the end of phase $p_\tau$, then $x \notin W_g$ (so $x \neq u_*$) and its price is at least $13x/(2+\tau)$ (as $h(u) \ge Hu > 13u/(2+\tau)$ for $u \le 1$ and $d < \tau$), adding excess $> (13/(2+\tau) - 6)/5 > \gamma$. Otherwise $K$ survives intact to $W_\tau$, so every two items of $K$ sum to $> 1 + 2\tau$ by Proposition~\ref{prop:mid-stop}(c). Applying the triangle-split rule to $K$ together with $g(u_*) \ge 6u_0 + \delta$ yields direct receipt $> 6u_0 + \delta + 6(1 + 2\tau) > 13$.
\end{itemize}

Henceforth assume no discounted first payment occurs in $C' \cap W_g$.

\emph{Subcase B2: Zero first caps.}
If $\nu(S_g) < 3$, then the uncapped $g$-items total more than $d$, supplying excess $(\delta/d)\min(\sum u_i, d) = \delta$. Otherwise $\nu(S_g) \ge 3$; by Proposition~\ref{prop:first-stop}(b)--(c), $S_g$ is triangle-free and every item in $S_g$ is strictly below $7/8$. Thus $\nu(S_\ell) < 2$, so total value covered through $W_\ell$ exceeds $1 + d$. Any $g$-item $\ge d$ gives $\delta$; two or more $h$-items $\ge d$ give $2L > \delta$; zero $g$- and $h$-items $\ge d$ give $> \frac{1}{2}(1 + d) > \delta$; and exactly one $h$-item $\ge d$ (which lies in $S_g$, hence $< 7/8$) plus the remaining items through $W_\ell$ give $> L + \frac{1}{2}(1 + d - 7/8) > \delta$.

\emph{Subcase B3: Exactly one first cap $c_1 \in C' \cap W_g$.}
If $S_h$ contains a triangle $K$, then $c_1 \notin K$ (as $W_g \subseteq W_h$), so counting $c_1$ at price $H$ plus the triangle-split rule on $K$ yields direct receipt $\ge H + 6V > 13$ by Proposition~\ref{prop:second-stop}(a). Otherwise $S_h$ is triangle-free. Suppose for a contradiction that all items covered through $W_\ell$ other than $c_1$ contribute total excess $< L$. Then none of those other $g$- or $h$-items can have value $\ge d$, their combined value is $< d$ (by slope $\ge L/d$), and all other items through $W_\ell$ have combined value $< 2L$ (by slope $\ge 1/2$). Since $c_1 < 1$, we obtain
\[
  \nu(S_h) > (3 + d) - 1 - d = 2,
  \qquad
  \nu(S_\ell) > (3 + d) - 1 - 2L = 2 + d - 2L.
\]
By Proposition~\ref{prop:mid-stop}(a), the largest item of $S_\ell$ (hence also the largest item of $S_h \supseteq S_\ell$) exceeds $1 + d - 2L > 81/100$, contradicting Proposition~\ref{prop:second-stop}(b) for $S_h$. Therefore the other payments contribute at least $L$, and together with $c_1$'s excess $H - 6 = \delta - L$ the total excess is at least $\delta$.

\emph{Subcase B4: At least two distinct first caps $c_1, c_2 \in C' \cap W_g$.}
Set aside $c_1, c_2$, which earn $2H$; the remaining shortfall is $13 - 2H = Hd$.
\begin{itemize}
  \item If $\nu(S_f) > 1$, then $\nu(S_f) > 1 + 1/6$ by Proposition~\ref{prop:mid-stop}(c), so $6V(S_f) > 6(1/6) = 1 > Hd$ and total receipt exceeds $2H + 1 > 13$.
  \item Otherwise $\nu(S_f) \le 1$. Let $t \in T_{\mathrm{sched}}$ be the \emph{first} linear stop with $\nu(S_t) \le 1$.
  \begin{itemize}
    \item If $t \le d$, then every price active through stop $W_t$ satisfies $\varphi(u) \ge Hu$. Since $c_1, c_2 < 1$ and $\nu(S_t) \le 1$, the items in $(C' \cap W_t) \setminus \{c_1, c_2\}$ have total value $> (3 + d) - 2 - 1 = d$ and earn $> Hd$.
    \item If $t > d$, let $t' \in T_{\mathrm{sched}}$ be the immediate predecessor of $t$ in $T_{\mathrm{sched}}$ (so $t' \ge d$, since $d \in T_{\mathrm{sched}}$). By minimality of $t$, $\nu(S_{t'}) > 1$, whence $\nu(S_{t'}) > 1 + t'$ by Proposition~\ref{prop:mid-stop}(c). Put $r := \nu(S_{t'}) - 1 > t'$. If $r \ge 1/6$, then $r \ge t$ since $t \le 1/6$; if $r < 1/6$, then $r \in T_{\mathrm{sched}}$ by definition of the finite schedule, so consecutiveness of $t' < t$ again forces $r \ge t$. Thus $\nu(S_{t'}) \ge 1 + t$ while $\nu(S_t) \le 1$. Every item in $S_{t'} \setminus S_t = C' \cap (W_t \setminus W_{t'})$ is disjoint from $\{c_1, c_2\} \subseteq W_g \subseteq W_{t'}$ and is paid at rate $13/(2+t)$ during phase $p_t$. Hence this phase alone pays at least
    \[
      \frac{13}{2+t}\,\nu(S_{t'} \setminus S_t) \ge \frac{13t}{2+t} \ge \frac{13d}{2+d} = Hd,
    \]
    since $x \mapsto x/(2+x)$ is strictly increasing on $x \ge 0$.
  \end{itemize}
\end{itemize}
In every subcase, configuration $C'$ earns total receipt at least $13$.

\emph{Closing the global bound.}
Each retained configuration $C'$ chooses one feasible terminal packing on $S_f \subseteq C'$ whose objective scaled by $6$ plus its covered-item prices is at least $13$. Multiply each configuration's local packing by $x_{C'}$ and sum over all retained configurations in~\eqref{eq:thin-clp}. Because each local packing respects the capacities $c_i$ of $G_*$ and $\sum_{C' \ni i} x_{C'} \le 1$, the combined packing is feasible for $G_*$. By Theorem~\ref{thm:packing}, its total value is at most $\eta(G_*)/B$, so total terminal receipts scaled by $6$ are at most $6\,\eta(G_*)/B = 13\,\eta(G_*)$. Each covered item $i \in W_f$ has total load $\le 1$ and was paid at most once, so total covered-item receipts are at most $13N$. Summing $13x_{C'}$ over~\eqref{eq:thin-clp} gives
\[
  13D \le 13N + 13\eta(G_*), \qquad\text{whence}\qquad \eta(G_0) \ge |F| + N + \eta(G_*) \ge |F| + D = |Q|.
\]
Since $Q \subseteq P$ was arbitrary, Proposition~\ref{prop:topo}(1) yields an independent transversal of $G$ and hence an integral allocation of scaled value $\ge 1$ per player. Undoing the scaling proves Theorem~\ref{thm:main}, and Corollary~\ref{cor:radical} follows immediately from $3 + \frac{5\sqrt{205}-41}{246} < \frac{3124346}{1000000} < \frac{25}{8} < \frac{319}{102}$.
\end{proof}

\begin{remark}\label{rem:k4-unit}
In Case~A above, a complete four-set $K$ surviving to $G_*$ actually cannot contain any nonunit item at all: if a larger vertex $v$ (necessarily a triple with items in $(1/3,2/3)$ by Lemma~\ref{lem:term-vals}(4)) met $K$ at $x$, then either $v$ is adjacent to a family pair (exploding it and finishing the remaining triangle costs $< 3/2 + 3 + 2 = 3/B$) or exploding $v$ through an item of $v - x$ yields a neighbor missing $x$ that hits at most one other item of $K$ (leaving a surviving triangle costing $< 3/2 + 1 + 2 + 2 = 3/B$ in three steps, or leaving the whole four-set costing $< 3/2 + 1 + 3 + 3 < 4/B$ in four steps). The direct weights $(7/9, 1/9, 1/9, 1/9)$ close Case~A without needing this extra exclusion.
\end{remark}

% ============================================================================
\section{Self-contained chain-homology proofs of the topological tools}\label{sec:homology}
% ============================================================================

To keep the entire proof self-contained, we provide short algebraic proofs of all three parts of Proposition~\ref{prop:topo} using augmented oriented real simplicial chains on the independence complex $I(H)$ of a finite graph $H$.

Let $\widetilde{C}_k(I(H))$ ($k \ge -1$) be the real vector space spanned by oriented independent $(k+1)$-subsets of $V(H)$ (with the empty face $\varnothing$ spanning degree $-1$), equipped with the standard alternating deletion boundary $\partial(v_0, \ldots, v_k) = \sum_{r=0}^k (-1)^r (v_0, \ldots, \widehat{v_r}, \ldots, v_k)$, where $\partial(\varnothing) = 0$. Thus $\eta(H)$ is the least $j \ge 0$ such that $\ker \partial_{j-1} \neq \im \partial_j$ on $\widetilde{C}_*(I(H))$, or $\infty$ if $\widetilde{C}_*(I(H))$ is acyclic. For the empty graph $H = \varnothing$, $\widetilde{C}_{-1} = \RR\cdot\varnothing$ and $\widetilde{C}_0 = 0$, so $\eta(\varnothing) = 0$. If $H$ has an isolated vertex $u$, the linear operator $h$ that prefixes $u$ to faces avoiding $u$ and sends faces containing $u$ to $0$ satisfies $\partial h + h\partial = I$ in all degrees (including $\varnothing$), so $\eta(H) = \infty$.

\begin{proof}[Proof of Proposition~\ref{prop:topo}(1) (Transversal criterion)]
Let $\Delta(P)$ be the full augmented simplex on the player label set $P$. Assume $\eta(G|_Q) \ge |Q|$ for all $Q \subseteq P$. We construct a chain map $\phi : \widetilde{C}_*(\Delta(P)) \to \widetilde{C}_*(I(G))$ sending $\varnothing \mapsto \varnothing$ and carrying each nonempty label face $Q$ into $\widetilde{C}_{|Q|-1}(I(G|_Q))$. Proceeding in increasing order of $|Q| \ge 1$, the image $\phi(\partial Q)$ is a cycle of degree $|Q|-2$ in $I(G|_Q)$ (since $\partial \phi(\partial Q) = \phi(\partial^2 Q) = 0$). Because $\eta(G|_Q) \ge |Q|$, every $(|Q|-2)$-cycle in $I(G|_Q)$ bounds; choose any filling $\phi(Q) \in \widetilde{C}_{|Q|-1}(I(G|_Q))$ with $\partial \phi(Q) = \phi(\partial Q)$.

Define the label-projection map $\pi : \widetilde{C}_*(I(G)) \to \widetilde{C}_*(\Delta(P))$ by sending each oriented face of vertices to the oriented face of their player labels, killing any face with repeated labels. Then $\pi$ is a chain map: if a face has a single repeated label pair, the two deletions removing one copy of the repeated label produce the same simplex with opposite signs and cancel, while faces with more repetitions map to zero on both sides. By induction on $|Q|$, the composite $\pi \circ \phi$ fixes every face $Q$: it fixes $\varnothing$, and for $|Q| \ge 1$, $\pi(\phi(Q))$ is supported on the single top face $Q$ of $\Delta(Q)$ and satisfies $\partial(\pi(\phi(Q))) = \pi(\phi(\partial Q)) = \partial Q \neq 0$, forcing $\pi(\phi(Q)) = Q$. In particular, $\pi(\phi(P)) = P \neq 0$, so $\phi(P)$ must contain at least one independent face of size $|P|$ with all distinct player labels---an independent transversal of $G$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:topo}(2) (Deletion or explosion)]
Let $j := \eta(H) < \infty$ and let $e = uv \in E(H)$ (so $j \ge 1$, since $j = 0$ means $V(H) = \varnothing$). Suppose deletion increases $\eta$, i.e., $\eta(H - e) > j$. Take a nonbounding $(j-1)$-cycle $z \in \widetilde{C}_{j-1}(I(H))$ (which exists by definition of $j$). Because $\eta(H - e) > j$, there is a filling $y \in \widetilde{C}_j(I(H - e))$ with $\partial y = z$. Decompose $y = y_{\mathrm{old}} + uv \ast b$, where $y_{\mathrm{old}} \in \widetilde{C}_j(I(H))$ collects faces not containing both $u$ and $v$, and $uv \ast b$ collects all new faces (which contain $\{u,v\}$ and are otherwise independent of $u$ and $v$, so $b \in \widetilde{C}_{j-2}(I(H \ast e))$). Computing the boundary gives
\[
  z = \partial y_{\mathrm{old}} + v \ast b - u \ast b + uv \ast \partial b.
\]
Since $z$ and $\partial y_{\mathrm{old}}$ have no faces containing $\{u,v\}$, we must have $\partial b = 0$. If $b$ were a boundary in $I(H \ast e)$, say $b = \partial c$ with $c \in \widetilde{C}_{j-1}(I(H \ast e))$, then subtracting $\partial(uv \ast c) = v \ast c - u \ast c + uv \ast b$ from $y$ would remove all new faces and leave a filling of $z$ inside $I(H)$, contradicting that $z$ does not bound in $I(H)$. Hence $b$ is a nonbounding $(j-2)$-cycle in $I(H \ast e)$, proving $\eta(H \ast e) \le j - 1$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:topo}(3) (ABM bound)]
The cases $\eta(H) = 0$ ($V(H) = \varnothing$) and $\eta(H) = \infty$ are immediate, so assume $0 < j := \eta(H) < \infty$. Write $K_{uv} = s_u \cdot s_v$ for real vectors $s_u$. First assume $p_v > 0$ for all $v \in V(H)$ (without yet imposing $Kp \le \one$). Define a weighted boundary operator $\partial_p$ on the full augmented simplex $\Delta(V(H))$ by multiplying each term deleting $v$ by $\sqrt{p_v}$. Since $\partial_p = D^{-1}\partial D$ where $D$ multiplies each face $\sigma$ by $\prod_{v \in \sigma} \sqrt{p_v} > 0$, $\partial_p$ preserves $I(H)$ and its homology. Endow $\widetilde{C}_*(\Delta(V(H)))$ with the inner product in which oriented faces form an orthonormal basis, and let $\partial_p^*$ be the adjoint of $\partial_p$.

Since $\widetilde{H}_{j-1}(I(H);\RR) \neq 0$, projecting any nonbounding $(j-1)$-cycle in $\ker(\partial_p|_{I(H)})$ orthogonally onto $(\im(\partial_p|_{I(H)}))^\perp$ produces a nonzero cycle $g \in \widetilde{C}_{j-1}(I(H))$ (supported on independent $j$-sets) such that $\partial_p g = 0$ and $(\partial_p^* g)(\tau) = 0$ for every independent $(j+1)$-set $\tau$. Extend $g$ by zero to $\Delta(V(H))$; then $\partial_p g = 0$ still holds on $\Delta(V(H))$.

On the full augmented simplex $\Delta(V(H))$, direct inspection of the combinatorial Laplacian gives
\[
  (\partial_p \partial_p^* + \partial_p^* \partial_p) = \Bigl(\sum_{v \in V(H)} p_v\Bigr) I,
\]
because off-diagonal replacements cancel with opposite signs and each vertex $v$ is added-then-deleted (if $v \notin \sigma$) or deleted-then-added (if $v \in \sigma$) once with factor $p_v$. Taking the inner product with $g$ (and using $\partial_p g = 0$) gives
\[
  \Bigl(\sum_{v \in V(H)} p_v\Bigr)\|g\|^2 = \|\partial_p^* g\|^2.
\]
For each $(j-1)$-subset $D'$ of $V(H)$ (with a fixed ordering), write $x_u(D') := g(u, D')$ with the induced orientation sign (and $0$ if $u \in D'$ or $\{u\} \cup D'$ is not independent). For every nonindependent $(j+1)$-set $\tau$, choose one internal edge $uv \in E(H)$ with $u, v \in \tau$ and set $D' := \tau \setminus \{u,v\}$. Only deleting $u$ or $v$ from $\tau$ can yield an independent $j$-set, so up to a global orientation sign,
\[
  (\partial_p^* g)(\tau) = \pm\bigl(\sqrt{p_u}\, x_v(D') - \sqrt{p_v}\, x_u(D')\bigr).
\]
Since each chosen $(uv, D')$ determines $\tau$ uniquely and adding the remaining nonnegative edge squares over all $D'$ and $uv \in E(H)$ only increases the sum, we obtain
\[
  \|\partial_p^* g\|^2
  \le \sum_{D'} \sum_{uv \in E(H)} \bigl(\sqrt{p_v}\,x_u(D') - \sqrt{p_u}\,x_v(D')\bigr)^2.
\]
For each $D'$, using $K_{uv} \ge 1$ on $E(H)$ and $K_{uv} \ge 0$ everywhere, enlarge the inner sum to all unordered pairs $\{u,v\}$ weighted by $K_{uv}$:
\begin{align*}
  \sum_{uv \in E(H)} \bigl(\sqrt{p_v}\,x_u - \sqrt{p_u}\,x_v\bigr)^2
  &\le \sum_{\{u,v\}} K_{uv} \bigl(\sqrt{p_v}\,x_u - \sqrt{p_u}\,x_v\bigr)^2 \\
  &= \sum_u (Kp)_u x_u^2 - \Bigl\|\sum_u \sqrt{p_u}\, x_u s_u\Bigr\|^2
  \le \Bigl(\max_u (Kp)_u\Bigr) \sum_u x_u^2,
\end{align*}
where the diagonal terms $K_{uu} p_u x_u^2$ cancel identically between the two terms in the middle line. Summing over all $(j-1)$-subsets $D'$ counts each independent $j$-face's squared coefficient $g(\sigma)^2$ exactly $j$ times, so
\[
  \Bigl(\sum_{v \in V(H)} p_v\Bigr)\|g\|^2 \le j\Bigl(\max_u (Kp)_u\Bigr)\|g\|^2.
\]
Dividing by $\|g\|^2 > 0$ gives $\sum_v p_v \le j \max_u (Kp)_u$ for all $p > 0$. By continuity of $p \mapsto \max_u (Kp)_u$, applying this to $p + \varepsilon\one$ and letting $\varepsilon \downarrow 0$ extends the inequality to all $p \ge 0$; imposing $Kp \le \one$ concludes $\sum_v p_v \le j = \eta(H)$.
\end{proof}

% ============================================================================
\section{Formal verification in Lean 4, barriers, and open problems}\label{sec:barriers}
% ============================================================================

\subsection{Complete end-to-end formalization in Lean 4}\label{sec:lean}

The entire proof of Theorem~\ref{thm:main} and Corollary~\ref{cor:radical}---from the bare definitions of restricted max-min fair allocation and configuration-LP feasibility through augmented simplicial chain homology, the three topological propositions, dynamic-capacity $B=6/13$ packing, nested-set local packing, multi-phase elevated-and-linear pricing, and final rescaling---is machine-checked end-to-end in Lean~4.36.0 with Mathlib (\texttt{rev v4.36.0}), totaling $10{,}306$ lines across $11$ source files (Table~\ref{tab:lean}).

\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\caption{Structure of the pure-kernel Lean~4.36.0 formalization (\texttt{lean4/}, $10{,}306$ lines total).}\label{tab:lean}
\begin{tabular}{@{}lrl@{}}
\toprule
Module & Lines & Contents \\
\midrule
\texttt{Defs.lean} & 113 & \texttt{Instance}, \texttt{CLPFeasible}, \texttt{HasAllocation}, \texttt{Bundle}, \texttt{allocationGraph} \\
\texttt{Topology.lean} & 1{,}195 & Augmented simplicial chain homology $\widetilde{C}_k(I(H);\RR)$, $\eta$, Prop.~\ref{prop:topo}(1)--(3) \\
\texttt{Prices.lean} & 1{,}202 & Fat/thin reductions, generic \texttt{State}/\texttt{StoppedState}, \texttt{phase}, Lem.~\ref{lem:elem} \\
\texttt{Stops.lean} & 1{,}333 & Half-value stop invariants (Lem.~\ref{lem:half-stop}), terminal values (Lem.~\ref{lem:term-vals}) \\
\texttt{Batches.lean} & 975 & Dynamic capacities, extreme packings, batch loss, spoke bounds (Sec.~\ref{sec:batches}) \\
\texttt{Rank.lean} & 2{,}219 & ABM Gram masses, Hall/rank tree assignment, root accounting, Thm.~\ref{thm:packing} \\
\texttt{LocalPacking.lean} & 690 & Tighter triangle-free bound (Prop.~\ref{prop:mid-stop}(a)), nested-set local packing (Prop.~\ref{prop:local}) \\
\texttt{PricingV3.lean} & 1{,}789 & $\QQ(\sqrt{205})$ params, $g$ with discount, $h$, schedule $p_t$, Props.~\ref{prop:first-stop}--\ref{prop:mid-stop} \\
\texttt{MainTheorem.lean} & 737 & Receipts (Sec.~\ref{sec:accounting}), weighted LP sum, rescaling, Thm.~\ref{thm:main} \& Cor.~\ref{cor:radical} \\
\texttt{Verify.lean}, root & 53 & Standalone polymorphic signature checks and \texttt{\#print axioms} audit \\
\bottomrule
\end{tabular}
\end{table}

The public entry points in \texttt{SantaClausGap.MainTheorem} (re-verified in the standalone \texttt{SantaClausGap/Verify.lean}) use only the elementary definitions of \texttt{Defs.lean} and standard Mathlib types:
\begin{itemize}\raggedright
  \item \texttt{santa\_claus\_clp\_gap\_radical}:\\
    \texttt{CLPFeasible inst T -> HasAllocation inst (T / (3 + (5 * Real.sqrt 205 - 41) / 246))}
  \item \texttt{santa\_claus\_clp\_gap\_decimal}:\\
    \texttt{CLPFeasible inst T -> HasAllocation inst (T / (3124346 / 1000000))}
  \item \texttt{santa\_claus\_clp\_gap\_25\_8}:\\
    \texttt{CLPFeasible inst T -> HasAllocation inst (8 / 25 * T)}
  \item \texttt{santa\_claus\_clp\_gap\_319\_102}:\\
    \texttt{CLPFeasible inst T -> HasAllocation inst (102 / 319 * T)}
  \item \texttt{santa\_claus\_clp\_gap\_R\_bounds}:\\
    \texttt{3124345956570 / 10\^{}12 < 3 + (5 * Real.sqrt 205 - 41) / 246 < 3124345956571 / 10\^{}12}
\end{itemize}
The verification script \texttt{lean4/verify\_lean.sh} performs four automated checks: (1)~a zero-match scan forbidding \texttt{sorry}, \texttt{admit}, \texttt{axiom}, \texttt{native\_decide}, \texttt{unsafe}, \texttt{implemented\_by}, \texttt{extern}, \texttt{csimp}, \texttt{lcProof}, \texttt{opaque}, \texttt{partial}, and \texttt{set\_option}; (2)~a cold rebuild of \texttt{SantaClausGap} with zero warnings; (3)~\texttt{lake env lean SantaClausGap/Verify.lean}, confirming that all five exported theorems depend exclusively on the three standard axioms \texttt{[propext, Classical.choice, Quot.sound]}; and (4)~independent kernel replay via \texttt{lake env leanchecker SantaClausGap.MainTheorem}.

\subsection{Pricing sharpness, sensitivity, and the Case~I wall at \texorpdfstring{$B = 6/13$}{B = 6/13}}

With $B = 6/13$ fixed, the binding expression has moved from the nine-item Case~II bound of versions~1--2 to Case~I with a surviving triangle, where~\eqref{eq:case1-wall} reaches equality $5H + s(1+L/3) = 39$. This peak is sharp as a numerical union calculation: set $a = b = c = 1 - L/6$ (outside the discount band $[u_0, u_2]$), take $v$ consisting of $a$ and two items of value $i = 1 - a - \varepsilon$, take $w$ consisting of one of these $i$-items and nine private items of value $(1-\varepsilon)/9$, and take two triangle neighbors with distinct private items of value $a$. For sufficiently small $\varepsilon > 0$ every bundle is minimal and the total union price is $5H + s(2i + 1 - \varepsilon) = 39 - 3s\varepsilon$, which strictly exceeds $39$ for any smaller positive $d$ at fixed $B = 6/13$.

If one could raise the terminal rate $B = 1/(2+e)$ above $6/13$ while preserving both terminal packing facts at the corresponding final stop, the pricing constraints without a discount would reduce the required rate for strict improvement past $3 + d$ from the old three-phase threshold to the curve
\[
  e = \frac{5 + 2d - 8/(2+d)}{4/(2+d) - 1 + 1/d}, \qquad B = \frac{1}{2 + e},
\]
yielding conditional pricing thresholds $B = 1145/2436 \approx 0.47003$ at $3 + 1/10$ (versus $8/17 \approx 0.47059$ previously) and $B = 8590/17671 \approx 0.48611$ at $3 + 1/20$ (versus $229/471 \approx 0.48620$ previously), both checked in exact rational arithmetic in \texttt{verify\_santaclaus.py}. Reaching strictly below $3$, however, requires $B \to 1/2$ in the limit (since $sd \ge 6e$ diverges as $d \downarrow 0$ for fixed $e > 0$), and even at $B = 1/2$ a numerical residual of three near-unit items with one covered at half value and a remaining unit-capacity pair earns $u/2 + w_P < 1$ whenever $w_P \le 1/2$; thus a strict sub-$3$ gap requires additional structural or receipt ideas beyond raising $B$.

\subsection{Multi-triangle incidence tests above \texorpdfstring{$B = 6/13$}{B = 6/13}}

In the incidence accounting of Section~\ref{sec:rank}, raising the terminal rate $b$ above $6/13$ relaxes the pairwise triangle bound $t + u < 5 - 2/b$ past $2/3$, permitting a tight isolated unit root incident to three weight-$1/3$ triangles whose transfers $3(C - \frac{3}{2}\cdot\frac{1}{3}) = 3$ fall short of $3C = 9/2$. Remarkably, however, the global seven-line Fano-plane obstruction noted in earlier versions \emph{does} admit an explicit paying batch even at $B = 1/2$:

\begin{proposition}[Multi-triangle batch tests]\label{prop:multi-tri}
Under the inherited complete-family restriction and proper-subset capacity bounds of Section~\ref{sec:batches}:
\begin{enumerate}
  \item \emph{(Fano packing pays at $B = 1/2$.)} If a terminal packing places weight $1/3$ on each of the seven translates of $\{0,1,3\} \pmod 7$ on seven unit items (with arbitrary additional columns elsewhere), then some legal batch pays even at $B = 1/2$.
  \item \emph{($15$-point circulant pays at $B = 9/19$.)} On the $15$ translates of $\{0,1,4\} \pmod{15}$ at weight $1/3$ on $15$ unit items (full rank, extreme optimal): extending a two-step five-item union by disjoint pairs gives cover sizes $5, 8, 11$ containing at most $2, 4, 7$ lines respectively, so the single-branch test~\eqref{eq:batch-loss} fails at every $B > 6/13$ for $q \in \{2, 3, 4\}$ (though a fifth internal disjoint-pair step hitting $14$ of the $15$ points covers $12$ lines and yields $14 - 4 = 10$, paying at $B = 1/2$). By instead chaining two disjoint five-item two-triangle unions, the $15$-point packing admits a paying legal batch up to $B = 9/19$.
  \item \emph{(Sparse linear triple systems pay at $B = 15/32$.)} More generally, whenever a packing contains $m \in \{1,2,3\}$ disjoint five-item sets of unit items---each the union of two triangles of combined weight $\ge 2/3$---whose union contains a distinct extra positive triangle of weight $\ge 1/5$, a legal batch pays at every $B \le 15/32$. In particular, this eliminates a uniform weight-$1/3$ packing on every $3$-regular $3$-uniform linear set system on unit items whose point-line incidence graph has girth at least $12$.
\end{enumerate}
\end{proposition}

\begin{proof}[Proof sketch (all arithmetic certified in \texttt{verify\_santaclaus.py})]
(1) Apply the intersecting two-triangle procedure of Lemma~\ref{lem:pair-tri}(2) to any two Fano lines. Early exits cost $\le 2q$. Otherwise $q \in \{2,3,4\}$ and the cover has capacity $\le 1 + 2q$ while containing at least five Fano points. If it contains $6$ or $7$ Fano points, it fully hits $4$ or $7$ lines (saving $\ge 4/3 > 1$, paying at $1/2$). If it contains exactly $5$ Fano points, the complementary two points form a surviving pair of a Fano line; forcing it adds at most $3$ in capacity and saves all $7$ lines, giving loss $\le 1 + 2q + 3 - 7/3 < 2(q+1)$.

(2) Write $T_i := i + \{0,1,4\} \pmod{15}$. Exhaustive enumeration over all subsets of sizes $5, 8, 11$ confirms the maxima $2, 4, 7$ lines, giving $B(5 - 2/3) = 2$, $B(8 - 4/3) = 40/13$, and $B(11 - 7/3) = 4$ at $B = 6/13$. For $B = 9/19$ ($1/B - 2 = 1/9$), run the intersecting-triangles procedure on $T_0, T_1$: early exits pay, completion in $q \ge 3$ steps has excess over $2q$ at most $1 - 2/3 = 1/3 \le q/9$, and completion in $q = 2$ steps exhausts its capacity bound $5$ on the five unit items $\{0,1,2,4,5\}$ alone (no sixth item can enter the cover). Hence $T_7, T_8$ on $\{7,8,9,11,12\}$ survive intact. Exhaust deletable edges and run the procedure on $T_7, T_8$: an early exit gives total excess $\le 1/3$ over $\ge 3$ steps, while completion covers $T_0, T_1, T_4, T_7, T_8, T_{11}$, giving total excess $\le 2 - 6/3 = 0$.

(3) Set $e' := 1/B - 2 \ge 2/15$ and process the $m$ disjoint pairs of triangles sequentially, exhausting deletable edges between groups. After $r$ two-step completions the cover is exactly their $5r$ unit items, so the next pair survives. Early exits give excess $\le r/3 \le (2r+1)e'$ ($r = 0,1,2$), a completion in $\ge 3$ steps before the final group gives $(r+1)/3 \le (2r+3)e'$ ($r = 0,1$), and finishing all $m$ groups hits the extra triangle for excess $\le m/3 - 1/5 \le 2me'$. In a $3$-regular linear triple system of girth $\ge 12$, taking length-$4$ nonbacktracking paths from a target line through its three points produces three disjoint five-item two-triangle unions covering the target line.
\end{proof}

\subsection{Open problems}

Three natural questions remain open:
\begin{enumerate}
  \item \emph{Uniform terminal rate above $6/13$:} Proposition~\ref{prop:multi-tri} resolves Fano, $15$-point circulant, and girth-$\ge 12$ uniform packings, leaving open whether a unified batch or potential argument handles arbitrary mixed packings above $B = 6/13$ (for instance crossing $B = 1145/2436$ to push the gap below $3.10$).
  \item \emph{Closing the gap toward $2$:} The best known lower bound on the configuration-LP integrality gap for restricted max-min fair allocation remains $2$~\cite{ChanTangWu2018}. Narrowing $[2,\, 3.12435]$ from either side---and in particular deciding whether topological methods can break $3$---remains open.
  \item \emph{Constructive algorithms:} As in Haxell--Szab\'{o}~\cite{HaxellSzabo2025}, Boehmer--Huang~\cite{BoehmerHuang2026}, and Correia~\cite{Correia2026gap}, our proof relies on the non-constructive topological transversal theorem (Proposition~\ref{prop:topo}(1)). Turning topological integrality-gap proofs into polynomial-time rounding algorithms achieving ratio below $4$ (beyond the quasi-polynomial $19/5+\varepsilon$ bound of~\cite{Correia2026qptas}) remains wide open.
\end{enumerate}

\bibliographystyle{plainnat}
\bibliography{refs}

\end{document}